\documentclass[11pt,a4paper]{article}

\usepackage[margin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tabularx}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[round,authoryear]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\F}{\mathcal{F}}
\newcommand{\Gcal}{\mathcal{G}}
\newcommand{\Hcal}{\mathcal{H}}
\newcommand{\Tcal}{\mathcal{T}}
\newcommand{\Dcal}{\mathcal{D}}
\newcommand{\Wcal}{\mathcal{W}}
\newcommand{\Jcal}{\mathcal{J}}
\newcommand{\Qsf}{\mathsf{Q}}
\newcommand{\Vsf}{\mathsf{V}}
\newcommand{\Reg}{\mathrm{Reg}}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\JSD}{\operatorname{JSD}}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\Unif}{\operatorname{Unif}}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\artanh}{\operatorname{artanh}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\dd}{\,\mathrm{d}}

\title{\textbf{Anytime Validity with a Finite Historical Baseline:}\\
\large Alignment and Parametric Redundancy}
\author{Jing Qian\thanks{\raggedright Code, simulation scripts, rational certificates, and Lean~4 formalization: \url{https://github.com/Civitasmass/finite-baseline-eprocesses} (code and Lean~4 pinned at commit \texttt{f684041}).}\\ \normalsize Independent Researcher}
\date{December 21, 2026}

\begin{document}
\maketitle

\begin{abstract}
When testing sequentially whether a prospective data stream departs from an unknown baseline distribution estimated only from a finite historical sample, the fixed-horizon log-optimal e-variable (num\'eraire) projects each look onto a moving null parameter that depends on the normalized monitoring horizon $u$. Inverting this moving projection reveals a common-null alignment mechanism: a single null law simultaneously aligns with a continuum of distinct alternative parameters indexed by $u$. As a consequence, the minimax expected logarithmic wealth loss---the price of anytime validity relative to the fixed-look num\'eraires---scales with the \emph{baseline information} $M$ (or baseline sample size $n$) rather than the monitoring horizon $U$: in the Gaussian shift model, for fixed $M$ our non-asymptotic bound $\log(1+\sqrt{2M/\pi})$ remains $O(1)$ uniformly across all $0<U\le\infty$, whereas as $M\to\infty$ the minimax regret follows the one-dimensional parametric redundancy law $\tfrac{1}{2}\log M + \log C + o(1)$, with additive constant matching Rissanen--Shtarkov pointwise minimax regret (Jeffreys arc length with $2\pi$ rather than Clarke--Barron's $2\pi e$).

We establish sharp results across three model classes. First, for Poisson rate-ratio monitoring ($0<\theta\le M$) and Gaussian additive-shift monitoring ($M=n\delta^2$), a common-null alignment inequality yields exact fixed-schedule saturation $\log K - R \asymp M^{-1/2}e^{-\kappa M}$ and exact known-alternative decay $\Reg_{\mathrm{known}}(M)\asymp M^{-1/2}e^{-\gamma M}$. Second, for Poisson monitoring on critical grids $\sqrt{M}\,\Delta_M\to d\in(0,\infty)$ and in continuous time ($d\to 0^+$), we determine the exact leading and constant terms $R = \tfrac{1}{2}\log M + \log C_d(U,r) + o(1)$ with interpolation kernel $H_d(z)=(2\Phi(dz/2)-1)/d$, establish a variational phase transition at $I(0,U)=2$ where the worst-case null scale crosses above the alternative cap, and interpret $\log C(U,r)$ directly as a Rissanen--Shtarkov Jeffreys-volume redundancy. Third, for Gaussian shifts we obtain an exact non-asymptotic upper bound $\log(1+\sqrt{2M/\pi}(1-(1+U)^{-1/2}))$ valid on every horizon $0<U\le\infty$ alongside matching critical-grid and continuous-time asymptotics; for general one-dimensional natural exponential families without steepness or MLE-existence assumptions, we prove $R_n = \tfrac{1}{2}\log n + O(1)$ via universal inference and a global $O(1)$ point-vs.-composite benchmark discrepancy, and show that a global KL near-tie on a disconnected parameter space can inflate that discrepancy to $\Omega(\sqrt{n})$. A pharmacovigilance simulation study translates this logarithmic price into power and stopping-time comparisons against oracle-calibrated CMaxSPRT, and an appendix documents the exact scope of our accompanying Lean~4 formalization.
\end{abstract}


\tableofcontents

\section{Introduction}\label{sec:intro}

Safe anytime-valid inference (SAVI) allows an analyst to monitor accumulating data continuously and stop at any data-dependent time without inflating Type~I error \citep{shafer2021testing,vovk2021evalues,howard2021time,ramdas2023game,grunwald2024safe,ramdas2025hypothesis}. For a fixed horizon and a simple alternative $Q$ against a composite null $\mathcal{P}$, the growth-rate optimal (GRO) test is given by the num\'eraire e-variable $B = \mathrm{d}Q/\mathrm{d}P^*$, where $P^*$ is the reverse information projection (RIPr) of $Q$ onto the effective convex hull of $\mathcal{P}$ \citep{li1999estimation,koolen2022log,lardy2024reverse,larsson2025numeraire}. When an experiment is monitored sequentially across a schedule $\mathcal{T}$ of looks, however, the fixed-look num\'eraires $(B_u)_{u\in\mathcal{T}}$ generally fail to form an e-process: optional stopping can exploit the variation of $B_u$ across time to achieve $\sup_{\tau\in\mathcal{T}}\E_P[B_\tau] > 1$.

How large is the unavoidable expected logarithmic wealth loss---the \emph{price of anytime validity}---paid by any valid e-process relative to the fixed-look num\'eraires? In a canonical scale-testing problem with unknown location over an increasing sample horizon $T\to\infty$, \citet{corenflos2026iterated} recently showed that the minimax regret grows at the iterated-logarithm rate $\Theta(\log\log T)$, while an explicit common test supermartingale achieves $O(\log T)$ regret. Earlier work on group-invariant e-processes \citep{perezortiz2024statistics}, sequential $k$-sample tests \citep{turner2024generic}, count-data monitoring \citep{lindon2022anytime}, betting-based testing \citep{waudbysmith2024estimating}, near-optimal sequential tests \citep{bibaut2022near}, and composite Ville inequalities \citep{ruf2023composite} developed rich methodology for anytime-valid monitoring, yet left open the sharp minimax cost when the null baseline itself is estimated from a \emph{finite historical sample}.

This finite-baseline monitoring problem arises across applied surveillance: in post-marketing drug and vaccine pharmacovigilance, the conditional maximized sequential probability ratio test (CMaxSPRT) of \citet{li2010conditional} extends MaxSPRT \citep{kulldorff2011maximized} precisely to handle expected Poisson counts estimated from finite historical data; in statistical process control, Phase~I parameter estimation fundamentally alters Phase~II run-length distributions \citep{jensen2006effects}; and in sequential change-point detection \citep{lorden1971procedures,pollak1985optimal,lai1995sequential,shin2024edetectors}, unknown pre-change parameters must be estimated from finite pre-change observations.

\subsection{Alignment, Scaling Parameter, and Parametric Redundancy}

Concretely, suppose an analyst first observes a historical baseline $X$ of fixed exposure $a$ (or sample size $n$) from an unknown law $P_\theta$, and then monitors an independent prospective process over normalized horizon $u = t/a \in (0,U]$ under the alternative that the prospective rate or mean shifts by a known map (a Poisson rate multiple $r\theta$, a Gaussian mean shift $\theta+\delta$, or a smooth shift $g(\theta)$ in a natural exponential family). Under the composite null $\mathcal{P}=\{P_\lambda\}$, baseline and prospective data share the same unknown parameter $\lambda$.

Because the historical baseline is finite, the pooled information fraction $u/(1+u)$ moves continuously with the look $u$. Consequently, the fixed-look num\'eraire $B_u$ is $\theta$-free and projects each alternative $Q_\theta$ onto a \emph{moving} null parameter---$\lambda_u(\theta)=\theta(1+ru)/(1+u)$ (Poisson), $\nu_u(\theta)=\theta+\frac{u}{1+u}m$ (Gaussian), and the pooled mean $\xi(m_u(\theta))=(\xi(\theta)+u\xi(g(\theta)))/(1+u)$ (1D NEFs). Inverting this relation reveals the central geometric mechanism of the paper:
\begin{quote}
\emph{One single null law $P_\lambda$ simultaneously aligns with a one-dimensional curve of distinct alternative parameters indexed by the monitoring look $u$.}
\end{quote}
Two structural consequences follow immediately:
\begin{enumerate}[label=(\arabic*),leftmargin=1.8em,itemsep=2pt]
\item \textbf{Scaling in baseline information rather than horizon.} Unlike horizon-driven asymptotics ($T\to\infty$) in \citet{corenflos2026iterated}, the minimax price of anytime validity here is governed by the \emph{baseline information} $M$ (or $n$), not by the monitoring horizon $U$. Indeed, for fixed $M$, Theorem~\ref{thm:gaussian-master} yields the non-asymptotic bound $R^G(M,\mathcal{C}_U)\le \log(1+\sqrt{2M/\pi})$, which stays $O(1)$ uniformly across all $0<U\le\infty$. Conversely, as baseline information $M\to\infty$ at fixed $U$, the continuum of aligned alternatives along the look curve acts like a one-dimensional parametric family of sample size $M$.
\item \textbf{Parametric redundancy along the look curve.} The exact continuous-time minimax regret takes the form
\[
  R \;=\; \tfrac{1}{2}\log M + \log\!\left(\frac{1}{\sqrt{2\pi}}\sup_{x>0}\sqrt{x}\int_{D(x)} v(u)\dd u\right) + o(1),
\]
where $v(u) = \sqrt{b(u)}\,|(\log c(u))'|$ (Poisson) or $v_G(u) = (1+u)^{-3/2}$ (Gaussian) is the square root of the Fisher information along the look-indexed family $u\mapsto Q_{\lambda c(u)}$. Thus common-null alignment converts the sequential price of anytime validity directly into a one-dimensional Rissanen--Shtarkov pointwise minimax redundancy governed by Jeffreys arc-length volume $\tfrac{1}{2}\log\frac{M}{2\pi} + \log\int\sqrt{I_1(u)}\dd u$ (notably carrying the $2\pi$ constant of pointwise regret rather than the $2\pi e$ constant of Clarke--Barron expected redundancy, a $0.5$-nat distinction explained in Proposition~\ref{prop:jeffreys}) \citep{shtarkov1987universal,clarke1990information,clarke1994jeffreys,rissanen1996fisher,xie2000asymptotic,grunwald2007minimum}---the same $\tfrac{1}{2}\log n$ penalty classical in Robbins--Siegmund mixture martingales \citep{robbins1970statistical,robbins1970boundary}, now derived as a sharp minimax theorem with exact additive constants.
\end{enumerate}

\paragraph{Relation to prior minimax tools and companion work.}
Methodologically, our upper and lower bounds build directly on the minimax framework of \citet{koolen2022log} and \citet{corenflos2026iterated}: normalizing by the Snell supremum $\eta_{\Tcal}(P)=\sup_\tau \E_P[B_\tau]$ instantiates \citet[Proposition~1(iii)]{corenflos2026iterated} (see also \citealp{peskir2006optimal} for optimal stopping), while our stopped-null mixture lower bounds instantiate the minimax duality of \citet[Theorem~5]{koolen2022log} and \citet[Lemma~1]{corenflos2026iterated}. Note also the precise minimax contrast: in our setting, the alternative $\{Q_\theta\}$ is composite in $\theta$ while the benchmark $B_u$ is $\theta$-free, paralleling Corenflos's location-invariant formulation while differing in that the look $u$ re-indexes the aligned alternative parameter along a curve of finite Jeffreys length. Our new analytical contributions are the common-null alignment geometry, the critical-grid interpolation kernel $H_d$ with causal simultaneous-bridge-exclusion lower bounds, the exact continuous variational phase transition ($I(0,U)=2$), the non-asymptotic $U=\infty$ Gaussian It\^o bound, and the global $O(1)$ point-vs.-composite benchmark equivalence for non-steep 1D NEFs.

In Section~\ref{sec:gaussian-nef}, our 1D NEF benchmark bound connects closely to \citet{grunwald2026simple} and \citet{hao2026general}, who characterize when fixed-horizon RIPr e-variables reduce to single-point or conditional likelihood ratios and quantify the $(\dim\Theta/2)\log n + O(1)$ gap between universal inference and conditional e-variables. The exact fixed-horizon RIPr structure for $k$-sample Gamma and Negative Binomial families---and constructive corrections to \citet{hao2024evalues}---are developed separately in our companion paper \citep{companion2026condgro}.

\subsection{Summary of Main Contributions}

Table~\ref{tab:overview} summarizes our main results and states honestly the narrow scope of our auxiliary Lean~4 verification (detailed fully in Appendix~\ref{app:lean}).

\begin{table}[t]
\centering
\footnotesize
\caption{Summary of main results across models and monitoring regimes. Here $M$ denotes the Poisson baseline cap ($r\neq 1$) or Gaussian shift energy ($M=n\delta^2$); $n$ is the baseline sample size in general 1D natural exponential families (NEFs). The rightmost column reports exact Lean~4 coverage (see Appendix~\ref{app:lean} for explicit exclusions).}
\label{tab:overview}
\begin{tabularx}{\textwidth}{@{}ll>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{0.21\textwidth}@{}}
\toprule
Result & Setting & Headline Rate or Structural Law & Lean~4 Scope \\
\midrule
Thm.~\ref{thm:alignment-fixedK} & Fixed $K$ looks (Pois./Gauss.) & $\log K - R \asymp M^{-1/2}e^{-\kappa M}$ & Jensen step \& affinity bounds only \\
Rem.~\ref{rem:supermartingale} & Common test supermartingales & $\E_{Q_\theta}[E_u]\le 1$, $\E_{Q_\theta}[\log E_u]\le 0$ (raw filtration) & Abstract change-of-measure step only \\
Prop.~\ref{prop:known-alt} & Known alternative ($K\ge 2$) & $0<\Reg_{\mathrm{known}}(M)\asymp M^{-1/2}e^{-\gamma M}$ & Stopped Jensen step only \\
Thms.~\ref{thm:poisson-grid}--\ref{thm:poisson-cont}, Prop.~\ref{prop:var-opt} & Poisson grid \& cont.\ time & $\tfrac{1}{2}\log M + \log C_d(U,r) + o(1)$; phase $I(0,U)=2$ & None for Thms.~\ref{thm:poisson-grid}--\ref{thm:poisson-cont}; Prop.~\ref{prop:var-opt} optimizer of piecewise-coded $J$ \& $H_d$ \\
Thm.~\ref{thm:gaussian-master}, Cor.~\ref{cor:gaussian-iid} & Gaussian shift ($0<U\le\infty$) & UB $\log(1+\sqrt{2M/\pi}(1-(1+U)^{-1/2}))$; sharp $C_d^G$ & Auxiliary $L^2$ integral identity only \\
Thm.~\ref{thm:nef-rate} & General 1D NEFs & $R_n = \tfrac{1}{2}\log n + O(1)$; global $O(1)$ discrepancy & Auxiliary tail integral identity only \\
Prop.~\ref{prop:curved-counterexample} & Disconnected bivariate normal & $\Omega(\sqrt{n})$ discrepancy from global KL near-tie & Not formalized \\
\bottomrule
\end{tabularx}
\end{table}

\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
\item \textbf{Common-null alignment and fixed-$K$ orders (Section~\ref{sec:structural}).}
Theorem~\ref{thm:alignment-fixedK} proves an abstract mutual-information alignment lower bound yielding explicit finite-sample bounds $\log K - R \le (K-1)e^{-AM}$ and sharp matching orders $\Theta(M^{-1/2}e^{-\kappa M})$. We establish an exact arbitrary-$K$ simultaneous Rao--Blackwell reduction (Lemma~\ref{lem:rao-blackwell}), exact two-look total-variation Snell identities (Proposition~\ref{prop:two-look-tv}), and sharp known-alternative decay $\Reg_{\mathrm{known}}(M)\asymp M^{-1/2}e^{-\gamma M}$ (Proposition~\ref{prop:known-alt}). We also note as a fork-convexity remark (Remark~\ref{rem:supermartingale}) why raw-filtration common test supermartingales collapse to zero power, and discuss coarsened/invariant filtrations.

\item \textbf{Exact Poisson asymptotics, Jeffreys redundancy, and variational phase transition (Section~\ref{sec:poisson}).}
For equally spaced grids $\Delta_M$ with $\sqrt{M}\,\Delta_M\to d\in(0,\infty)$ and in continuous time ($d\to 0^+$), Theorems~\ref{thm:poisson-grid}--\ref{thm:poisson-cont} and Corollary~\ref{cor:poisson-outer} prove $R = \tfrac{1}{2}\log M + \log C_d(U,r) + o(1)$ with interpolation kernel $H_d(z)=(2\Phi(dz/2)-1)/d$. Section~\ref{sec:redundancy} establishes the exact Jeffreys-volume / Shtarkov redundancy interpretation (Proposition~\ref{prop:jeffreys}) and discusses unknown-$r$ ($k=2$ redundancy) and $M$-free adaptive regret. Proposition~\ref{prop:var-opt} completely solves the continuous variational problem, revealing a phase transition at $I(0,U)=2$ ($r_{\mathrm{crit}}(1)\approx 10.971$, $r_{\mathrm{crit}}(\infty)\approx 3.277$) and giving its operational interpretation.

\item \textbf{Non-asymptotic Gaussian bounds and general 1D NEF rate (Section~\ref{sec:gaussian-nef}).}
Theorem~\ref{thm:gaussian-master} proves the exact finite-sample Gaussian upper bound $\log(1+\sqrt{2M/\pi}(1-(1+U)^{-1/2}))$ valid on every horizon $0<U\le\infty$, matching sharp continuous, dense, critical, and sparse asymptotics, and Corollary~\ref{cor:gaussian-iid} transfers this exactly to discrete i.i.d.\ samples under full filtrations. For arbitrary 1D natural exponential families \citep{barndorff1978information} without steepness or MLE-existence assumptions, Theorem~\ref{thm:nef-rate} proves $R_n = \tfrac{1}{2}\log n + O(1)$ via universal inference \citep{wasserman2020universal} and a global $O(1)$ point-vs.-composite benchmark discrepancy bound. Proposition~\ref{prop:curved-counterexample} shows that a global KL near-tie across a disconnected parameter space inflates that discrepancy to $\Omega(\sqrt{n})$.

\item \textbf{Pharmacovigilance simulation study (Section~\ref{sec:simulations}).}
We translate the logarithmic regret into empirical Type~I error, power, and mean stopping time for Poisson surveillance with a finite historical baseline, comparing the gated Snell e-process $E^{\mathrm{Snell}}$, cap-free universal inference $E^{\mathrm{UI}}$, uniform mixture $B_u/K$, oracle $B_u$, and \citet{li2010conditional}'s CMaxSPRT across $M\in\{25,50,100,200,400\}$.
\end{enumerate}
Appendices~\ref{app:snell-rational}--\ref{app:lean} collect the fixed-null Snell counterexample certificate, complete technical proofs for the fixed-$K$ matching orders, and an explicit, strictly bounded audit of our auxiliary Lean~4 formalization.

\section{Experiments, Alignment, and Structural Results}\label{sec:structural}

\subsection{Experiments, Filtrations, and Minimax Regret}

We work in normalized time units of one baseline exposure. For physical baseline exposure $a>0$ and physical monitoring horizon $T>0$, set $u=t/a$ and $U=T/a$. This deterministic increasing time change induces a bijection on stopping times and preserves all expected logarithmic losses. Throughout, all logarithms are natural, $-\log 0 = +\infty$, and $\phi,\Phi$ denote the standard normal density and cumulative distribution function.

We use the canonical baseline-and-path space equipped with the raw observation filtration. The pre-observation $\sigma$-field $\F_-=\{\varnothing,\Omega\}$ is trivial, the baseline $X$ is observed at time $0$ with $\F_0=\sigma(X)$, and the initial unit of capital is pre-committed at $\F_-$ \emph{before} observing $X$. Operationally, this models a pre-registered monitoring protocol where the investigator commits to prospective surveillance prior to conditioning on the historical baseline count; allowing a post-baseline stop at $E_0=1$ after observing $X$ would allow the analyst to abort monitoring based on $X$ alone, collapsing every valid process to zero power (Remark~\ref{rem:supermartingale}). Given a nonempty monitoring schedule $\Tcal$ of positive looks (either a finite grid $\{u_1,\dots,u_K\}$ with $0<u_1<\dots<u_K\le U$, or a continuous interval $(0,U]$ or $(0,\infty)$), a process $E=(E_u)_{u\in\Tcal}$ is \emph{valid} (an e-process) if it is nonnegative, adapted (progressively measurable in continuous time), has measurable stopped values, and satisfies
\begin{equation}\label{eq:validity}
\E_P[E_\tau]\le 1
\qquad\text{for every null }P\text{ and every stopping time }\tau\text{ taking values in }\Tcal.
\end{equation}
Decisions may depend on the entire observed path; independent external randomization preserves \eqref{eq:validity} by conditioning on the seed and integrating.

\paragraph{Poisson rate-ratio experiment.}
Under the null $P_\lambda=P_{\lambda,1}$ ($\lambda\in(0,\infty)$), $X\sim\Pois(\lambda)$ and an independent homogeneous Poisson process $N=(N_u)_{u\ge 0}$ has rate $\lambda$. Under the alternative $Q_\theta=Q_{\theta,r}$, $X\sim\Pois(\theta)$ and $N$ has rate $r\theta$, with $r>0$ fixed and known and $0<\theta\le M$ (we also use $Q_\theta$ for $\theta>M$ in likelihood identities). Let $\F_u=\sigma(X,N_s:0\le s\le u)$, $S_u=X+N_u$, and define
\begin{equation}\label{eq:poisson-helpers}
\begin{aligned}
b(u)&=1+u,& f(u)&=1+ru,& c(u)&=\frac{b(u)}{f(u)},\\
g(u)&=(\log c(u))'=\frac{1-r}{b(u)f(u)},& h(u)&=|g(u)|,& v(u)&=\sqrt{b(u)}\,h(u).
\end{aligned}
\end{equation}
Multiplying baseline and increment likelihood ratios over partitions ending at $u$ yields
\[
\left.\frac{\dd Q_\theta}{\dd P_\lambda}\right|_{\F_u}
= e^{b(u)\lambda-f(u)\theta}(\theta/\lambda)^{S_u}r^{N_u}.
\]
Setting $\theta=\lambda c(u)$ cancels $\lambda$ completely and defines the fixed-look num\'eraire
\begin{equation}\label{eq:poisson-numeraire}
B_u = r^{N_u} c(u)^{S_u} = \left.\frac{\dd Q_{\lambda c(u)}}{\dd P_\lambda}\right|_{\F_u},
\qquad S_u\sim\Pois(f(u)\theta)\text{ under }Q_\theta,
\end{equation}
with the convention $B_0=1$. Since $c'(u)=(1-r)/f(u)^2$, $c$ is strictly monotone whenever $r\neq 1$.

\paragraph{Gaussian additive-shift experiment.}
Under $P_\nu$ ($\nu\in\R$), $X\sim N(\nu,1)$ and $Y_u=\nu u+W_u$. Under $Q_\theta=Q_{\theta,m}$ ($\theta\in\R$), $X\sim N(\theta,1)$ and $Y_u=(\theta+m)u+W_u$, where $W$ is standard Brownian motion independent of $X$ and $m=\sqrt{M}>0$ (reflection handles $m<0$). Let $\F_u=\sigma(X,Y_s:0\le s\le u)$, $S_u=X+Y_u$, $Z_u=S_u/b(u)$, and define
\begin{equation}\label{eq:gaussian-helpers}
b(u)=1+u,\quad w(u)=\frac{u}{b(u)},\quad h_G(u)=w'(u)=b(u)^{-2},\quad v_G(u)=\sqrt{b(u)}\,h_G(u)=b(u)^{-3/2}.
\end{equation}
For any $\theta,\nu\in\R$, putting $p=\theta-\nu$ and $q=\theta+m-\nu$, the log-likelihood ratio of $Q_\theta$ to $P_\nu$ on $\F_u$ is $p(X-\nu)-\tfrac{1}{2}p^2 + q(Y_u-\nu u)-\tfrac{u}{2}q^2$. Setting $\theta=\nu-w(u)m$ yields $p+uq=0$ and cancels $\nu$, producing the Gaussian fixed-look num\'eraire
\begin{equation}\label{eq:gaussian-numeraire}
B_u = \exp\!\left\{\frac{m}{b(u)}(Y_u-uX)-\frac{w(u)m^2}{2}\right\}
= \left.\frac{\dd Q_{\nu-w(u)m}}{\dd P_\nu}\right|_{\F_u},
\end{equation}
with $S_u\sim N(b(u)\theta+um,\,b(u))$ under $Q_\theta$.

In both experiments all laws on any finite $\F_u$ are mutually equivalent, $\E_P[B_u]=1$ for every null $P$, and each $Q_\theta$ matches the point null $\lambda_u(\theta)=\theta/c(u)$ (Poisson) or $\nu_u(\theta)=\theta+w(u)m$ (Gaussian). For any fixed-look e-variable $D$, $\E_{Q_\theta}[D/B_u]=\E_{P_{\mathrm{match}}}[D]\le 1$, so Jensen's inequality confirms that $B_u$ uniquely maximizes $\E_{Q_\theta}[\log D]$. With $L_u(Q,E):=\E_Q[-\log(E_u/B_u)]\in[0,\infty]$, we study the minimax anytime-validity regrets
\begin{equation}\label{eq:regret-defs}
\begin{aligned}
R(M,\Tcal,r) &= \inf_{E\text{ valid}}\ \sup_{0<\theta\le M,\;u\in\Tcal} L_u(Q_{\theta,r},E),\\
R^G(M,\Tcal) &= \inf_{E\text{ valid}}\ \sup_{\theta\in\R,\;u\in\Tcal} L_u(Q_{\theta,\sqrt{M}},E),\\
\Reg_{\Tcal}(Q) &= \inf_{E\text{ valid}}\ \sup_{u\in\Tcal} L_u(Q,E).
\end{aligned}
\end{equation}
On any finite schedule of size $K$, the uniform-mixture process $E_u=B_u/K$ is valid since $B_\tau\le \sum_{k=1}^K B_{u_k}$ and attains regret $\log K$ \citep[Proposition~1(ii)]{corenflos2026iterated}. Restriction preserves validity, so all three regrets are nondecreasing under schedule inclusion.

\subsection{Common-Null Alignment and Fixed-Schedule Saturation}

For a finite schedule $\Tcal=\{u_1,\dots,u_K\}$ ($0<u_1<\dots<u_K\le U$), abbreviate $B_k=B_{u_k}$, $b_k=b(u_k)$, $c_k=c(u_k)$, $f_k=f(u_k)$, $w_k=w(u_k)$, and $c_*=\max_{1\le k\le K} c_k$. For $a,b>0$ let
\[
\mathcal{C}(a,b)=\sup_{s\in[0,1]}\{sa+(1-s)b-a^s b^{1-s}\}
\]
be the Poisson Chernoff exponent, and define the schedule exponents
\begin{equation}\label{eq:fixedK-exponents}
\begin{aligned}
A_P &= \min_{i<j}\frac{(\sqrt{c_i}-\sqrt{c_j})^2}{2c_*}, &
A_G &= \min_{i<j}\frac{(w_i-w_j)^2}{8},\\
\kappa_P &= \min_{i<j}\frac{f_i\,\mathcal{C}(c_i,c_j)}{c_*}, &
\kappa_G &= \min_{i<j}\frac{b_i(w_j-w_i)^2}{8}.
\end{aligned}
\end{equation}

\begin{theorem}[Common-null alignment and fixed-$K$ exact saturation]\label{thm:alignment-fixedK}
\leavevmode
\begin{enumerate}[label=(\roman*),leftmargin=1.8em]
\item \emph{(Abstract alignment inequality.)} Let $t_1<\dots<t_K$ be looks on a filtered space, and suppose a single null $P$ and alternative laws $Q_1,\dots,Q_K$ satisfy $Q_k\ll P|_{\F_{t_k}}$ with $B_k=\dd Q_k/\dd(P|_{\F_{t_k}})$. For any prior $\pi=(\pi_1,\dots,\pi_K)$ on $\{1,\dots,K\}$, draw $J\sim\pi$ and data from $Q_J$. For any $\F_{t_1}$-measurable statistic $Z$ and any process $E$ satisfying \eqref{eq:validity},
\begin{equation}\label{eq:alignment-mi}
\max_{1\le k\le K}\E_{Q_k}[-\log(E_{t_k}/B_k)]
\ge \sum_{k:\pi_k>0}\pi_k\E_{Q_k}[-\log(E_{t_k}/B_k)]
\ge I(J;Z).
\end{equation}
In particular, for two looks with $\pi=(\tfrac{1}{2},\tfrac{1}{2})$, the lower bound is the Jensen--Shannon divergence $\JSD(Q_1^Z\Vert Q_2^Z)$.
\item \emph{(Finite-sample exponential saturation.)} Fix $K\ge 2$, $r\neq 1$, and $m=\sqrt{M}>0$. For every $M>0$,
\begin{equation}\label{eq:fixedK-nonasymp}
0\le \log K - R(M,\Tcal,r) \le (K-1)e^{-A_P M},
\qquad
0\le \log K - R^G(M,\Tcal) \le (K-1)e^{-A_G M}.
\end{equation}
\item \emph{(Sharp exponential-polynomial orders.)} As $M\to\infty$ with $\Tcal$ fixed,
\begin{equation}\label{eq:fixedK-sharp}
\log K - R(M,\Tcal,r) \asymp M^{-1/2}e^{-\kappa_P M},
\qquad
\log K - R^G(M,\Tcal) \asymp M^{-1/2}e^{-\kappa_G M}.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part (i).} This is an instance of the stopped-null duality of \citet[Theorem~5]{koolen2022log} and \citet[Lemma~1]{corenflos2026iterated} specialized to an $\F_{t_1}$-measurable decision rule. Set $V_k=E_{t_k}/B_k$ on $\{0<B_k<\infty\}$ and $0$ elsewhere. For any adapted nonnegative $(\alpha_k)_{k=1}^K$ summing pathwise to $1$, stopping at the first $k$ with $\sum_{i\le k}\alpha_i$ exceeding an independent $\Unif(0,1)$ draw defines a randomized stopping time; conditioning on the seed and changing measure from $P$ to $Q_k$ gives
\begin{equation}\label{eq:alpha-constraint}
\sum_{k=1}^K \E_{Q_k}[\alpha_k V_k] \le \sum_{k=1}^K \E_P[\alpha_k E_{t_k}] \le 1.
\end{equation}
Taking $\mu=\sum_k \pi_k Q_k^Z$ and the $\F_{t_1}$-measurable posterior $\alpha_k(z)=\pi_k(\dd Q_k^Z/\dd\mu)(z)$ (defaulting to $\pi$ on the $\mu$-null set), we have $I(J;Z)=\E[\log(\alpha_J(Z)/\pi_J)] = H(\pi)-H(J\mid Z)\in[0,\log K]$. Since $\E[\alpha_J(Z)V_J/\pi_J]\le 1$ by \eqref{eq:alpha-constraint}, Jensen's inequality gives $\E[\log(V_J\alpha_J(Z)/\pi_J)]\le 0$, proving \eqref{eq:alignment-mi}. Likewise, for uniform $\pi$ and any strictly positive adapted $(\alpha_k)$ with integrable $\log\alpha_k$,
\begin{equation}\label{eq:seq-alpha-lb}
\max_k \E_{Q_k}[-\log V_k]\ge \log K - \frac{1}{K}\sum_{k=1}^K \E_{Q_k}[-\log\alpha_k].
\end{equation}

\emph{Part (ii).} Apply \eqref{eq:alignment-mi} with $Z=X$ and uniform $\pi$, aligning all $K$ looks at the single null $\lambda_*=M/c_*$ with $\theta_k=\lambda_* c_k\le M$ (Poisson) or $\nu=0$ with $\theta_k=-w_k m$ (Gaussian). Writing $p_k$ for the baseline densities, $\log(1+x)\le \sqrt{x}$ ($x\ge 0$) and subadditivity of $\sqrt{\cdot}$ yield
\begin{equation}\label{eq:entropy-affinity}
H(J\mid X) = \frac{1}{K}\sum_{k=1}^K \int p_k \log\!\left(1+\sum_{j\neq k}\frac{p_j}{p_k}\right)
\le \frac{1}{K}\sum_{k=1}^K\sum_{j\neq k}\int \sqrt{p_k p_j}.
\end{equation}
Evaluating the Hellinger affinities $\int\sqrt{p_k p_j} = e^{-(\sqrt{a}-\sqrt{b})^2/2}$ (Poisson) and $e^{-(a-b)^2/8}$ (Gaussian) and combining with $E_k=B_k/K$ proves \eqref{eq:fixedK-nonasymp}.

\emph{Part (iii).} The matching sharp rates \eqref{eq:fixedK-sharp} use the full sequential path through \eqref{eq:seq-alpha-lb} (upper bound on $\log K - R$) and an overlap lower bound on $\E_P[B_\tau]$ together with a tilted-payoff modification at large $\lambda$ in the Poisson case (lower bound on $\log K - R$). Full details are given in Appendix~\ref{app:fixedK-proofs}.
\end{proof}

\begin{remark}[Fork-convexity collapse of raw-filtration test supermartingales and coarsened filtrations]\label{rem:supermartingale}
In the raw observation filtration $\F_u = \sigma(X, N_s: 0\le s\le u)$ (or $\sigma(X, Y_s: 0\le s\le u)$), \emph{no nontrivial common nonnegative test supermartingale exists}: if $E$ is nonnegative and adapted with $\E_P[E_0]\le 1$ and $\E_P[E_v\mid\F_u]\le E_u$ for every null $P$ and $0\le u<v$, then under every alternative $Q_\theta$ (Poisson with rate $r\theta$ or Gaussian with shift $m$), setting $\xi=r\theta$ or $\xi=\theta+m$ expresses $Q_\theta|_{\F_v} = H(X)\cdot P_\xi|_{\F_v}$ with strictly positive $\F_0$-measurable $H(X)$. Hence for $A\in\F_u$, $\E_{Q_\theta}[\ind_A E_v] = \E_{P_\xi}[H\ind_A E_v] \le \E_{P_\xi}[H\ind_A E_u] = \E_{Q_\theta}[\ind_A E_u]$, forcing $\E_{Q_\theta}[E_u]\le \E_{Q_\theta}[E_0] = \E_{P_\theta}[E_0]\le 1$ and $\E_{Q_\theta}[\log E_u]\le 0$ at every finite $u\ge 0$. The same argument shows why allowing a post-baseline stop at $E_0=1$ collapses all power.

This is a one-step instance of the \emph{fork-convexity} phenomenon of \citet{ramdas2022testing}, \citet{ramdas2022admissible}, and \citet{ruf2023composite}: switching from $P_\theta$ to $P_\xi$ immediately after observing $X$ places $Q_\theta$ inside the fork-convex hull of the composite null. By contrast, in the unknown-location variance problem of \citet[Proposition~S6]{corenflos2026iterated}, shifting the null mean never alters the conditional variance, so a common test supermartingale exists at cost $O(\log T)$. Whether nontrivial test supermartingales exist in a \emph{coarsened} or \emph{maximal-invariant} filtration that withholds $X$ at $t=0$ (for example, tracking only differences $Y_u - uX$ in the Gaussian shift model as in \citealp{perezortiz2024statistics} or combining filtrations via adjusters as in \citealp{choe2024combining}) is an interesting distinct question: in the Gaussian difference filtration $\Gcal_u = \sigma(Y_s - sX : 0\le s\le u)$, $Q_\theta$ is no longer a time-$0$ change of measure from any single $P_\xi$, though any $\Gcal$-adapted process that remains valid for $\F$-stopping times is still subject to our lower bound $\tfrac{1}{2}\log M + \log C_0^G(U) + o(1)$.
\end{remark}

\subsection{Simultaneous Rao--Blackwell Reduction, Two-Look Identities, and Known Alternatives}

Let $\eta_{\Tcal}(P):=\sup_{\tau\in\Tcal}\E_P[B_\tau]$. In the Gaussian model, translation invariance $(X,Y_s)\mapsto(X-\nu,Y_s-\nu s)$ implies that $\eta_{\Tcal}^G(M)=\eta_{\Tcal}(P_\nu)$ is independent of $\nu$. On a finite grid $\Tcal=\{u_1,\dots,u_K\}$ ($u_0=0$), denote increments by $D_i=N_{u_i}-N_{u_{i-1}}$ (Poisson) or $D_i=Y_{u_i}-Y_{u_{i-1}}$ (Gaussian), and set $\Hcal_k=\sigma(S_1,D_2,\dots,D_k)$.

\begin{lemma}[Simultaneous arbitrary-$K$ Rao--Blackwell reduction]\label{lem:rao-blackwell}
For every valid process $E$ on $\Tcal=\{u_1,\dots,u_K\}$, there exist parameter-free nonnegative measurable functions $a_k$ such that $\widetilde E_k=B_k\,a_k(S_1,D_2,\dots,D_k)$ is valid for the full observation filtration $\F$, never increases $\sup_{\tau\text{ full}}\E_P[\widetilde E_\tau]$ at any null $P$, and satisfies $L_k(Q_\theta,\widetilde E)\le L_k(Q_\theta,E)$ for every $k$ and every $\theta$.
\end{lemma}

\begin{proof}
Pick any reference $\theta_*$ and let $a_k(S_1,D_2,\dots,D_k)=\E_{Q_{\theta_*}}[E_k/B_k\mid\Hcal_k]$. Because $\dd Q_\theta/\dd Q_{\theta_*}$ on $\F_{u_k}$ depends only on $S_k=S_1+\sum_{i=2}^k D_i\in\Hcal_k$, $a_k$ is a common version under every $Q_\theta$; conditional Jensen gives $L_k(Q_\theta,\widetilde E)\le L_k(Q_\theta,E)$. Fixing any null $P$, we have $\E_P[\ind_A\widetilde E_k]=\E_P[\ind_A E_k]$ for all $A\in\Hcal_k$, and $\widetilde E_k=B_1 C_k$ with $C_k\in\Hcal_k$. The backward Snell envelope $W_K=C_K$, $W_i=\max\{C_i,\E_P[W_{i+1}\mid\F_{u_i}]\}$ admits $\Hcal_i$-measurable versions (since $D_{i+1}\perp\F_{u_i}$ under $P$), so its attaining stopping time uses only $\Hcal$, proving $\sup_{\tau\text{ full}}\E_P[\widetilde E_\tau]=\sup_{\tau\text{ reduced}}\E_P[E_\tau]\le \sup_{\tau\text{ full}}\E_P[E_\tau]$.
\end{proof}

\begin{proposition}[Exact two-look total-variation identities]\label{prop:two-look-tv}
For any pair of looks $0<u_1<u_2$, letting $Q^{[k]}$ denote the tilt $B_k\dd P$ on $\F_{u_k}$,
\begin{equation}\label{eq:two-look-abstract}
\eta_{\{u_1,u_2\}}(P) = 1 + \TV\!\left(Q^{[1]},\, Q^{[2]}|_{\F_{u_1}}\right).
\end{equation}
Explicitly, with $\TV(A,D)=\sup_F|A(F)-D(F)|$,
\begin{equation}\label{eq:two-look-explicit}
\begin{aligned}
\eta_{\{u_1,u_2\}}(\lambda) &= 1 + \TV\!\big(\Pois(b_1\lambda),\,\Pois(b_1(c_2/c_1)\lambda)\big),\\
\eta_{\{u_1,u_2\}}^G(M) &= 2\Phi\!\left(\frac{\sqrt{M}\,(u_2-u_1)}{2\sqrt{1+u_1}\,(1+u_2)}\right).
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Any stopping rule on $\{u_1,u_2\}$ is determined by $F=\{\tau=u_1\}\in\F_{u_1}$, yielding $\E_P[B_\tau]=1+Q^{[1]}(F)-Q^{[2]}(F)$ whose supremum over $F$ is $1+\TV(Q^{[1]},Q^{[2]}|_{\F_{u_1}})$. Because the ratio of the two densities on $\F_{u_1}$ depends only on $S_1$, it suffices to take the total variation of the marginal laws of $S_1$, giving \eqref{eq:two-look-explicit}.
\end{proof}

Even when the analyst knows the exact alternative parameter $\theta$ in advance, the composite-null validity constraint \eqref{eq:validity} forces a strictly positive anytime-validity price whenever $K\ge 2$. Define the known-alternative exponents
\begin{equation}\label{eq:known-alt-exponents}
\gamma_P = \min_{i<j} b_i\,\mathcal{C}(c_i^{-1}, c_j^{-1}) \ge \kappa_P > 0,
\qquad
\gamma_G = \kappa_G = \min_{i<j}\frac{b_i(w_j-w_i)^2}{8}.
\end{equation}

\begin{proposition}[Known-alternative strict positivity and exact decay]\label{prop:known-alt}
Fix $\Tcal=\{u_1,\dots,u_K\}$ with $K\ge 2$, $r\neq 1$, and any $\theta_0\in\R$. Put $\Reg_P(M)=\Reg_{\Tcal}(Q_{M,r})$ and $\Reg_G(M)=\Reg_{\Tcal}(Q_{\theta_0,\sqrt{M}})$ (independent of $\theta_0$). Then for every $M>0$,
\[
0 < \Reg_P(M) \le M\{r u_K\log r + f_K\log c_K\},
\qquad
0 < \Reg_G(M) \le \frac{w_K}{2}M,
\]
and as $M\to\infty$, both regrets decay exponentially with exact polynomial prefactor:
\begin{equation}\label{eq:known-alt-orders}
\Reg_P(M)\asymp M^{-1/2}e^{-\gamma_P M},
\qquad
\Reg_G(M)\asymp M^{-1/2}e^{-\gamma_G M}.
\end{equation}
\end{proposition}

\begin{proof}[Proof outline]
The small-$M$ upper bounds come from the trivial process $E\equiv 1$. Strict positivity and the lower half of \eqref{eq:known-alt-orders} follow from Lemma~\ref{lem:known-alt-lb} in Appendix~\ref{app:fixedK-proofs}: fixing $i<j$, testing against the null $P_{\xi_j}$ matching $Q$ at look $j$, and setting $W=\dd Q^{[i]}/\dd(Q|_{\F_{u_i}})$ and $F=\{W\ge 4\}$, weighting the stopped constraint at $P_{\xi_j}$ with the two deterministic constraints yields $\Reg_{\Tcal}(Q)\ge \tfrac{1}{2}\log(3/2)\,Q(W\ge 4)>0$. The matching upper half of \eqref{eq:known-alt-orders} is achieved by conditioning a sequential-selection process on an auxiliary process $Z$ matching the marginal laws of $S_k$ (Appendix~\ref{app:fixedK-proofs}).
\end{proof}

\begin{remark}[Non-monotonicity of known-alternative regret]\label{rem:nonmonotone}
Because $\Reg_P(M)$ and $\Reg_G(M)$ are strictly positive for every $M>0$ while vanishing at both extremes $M\to 0^+$ and $M\to\infty$ by Proposition~\ref{prop:known-alt}, neither function is monotone on $(0,\infty)$. Figure~\ref{fig:fixedK} illustrates both fixed-$K$ saturation \eqref{eq:fixedK-sharp} and certified non-monotonicity of $\Reg_G(M)$ on $\{0.5,1.0\}$ ($\kappa_G=\gamma_G=1/192$), where analytic bounds (reproduced by \texttt{paper/scripts/generate\_figures\_and\_certificates.py}) certify $\Reg_G(0.05)\le 0.0125 < 0.0334 \le \Reg_G(35)$ and $\Reg_G(1200)\le 5.93\times 10^{-4}$.
\end{remark}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig4_fixedK_and_nonmonotone.pdf}
\caption{Fixed-schedule saturation and known-alternative regret for Gaussian shifts on $\Tcal=\{0.5,1.0\}$ ($\kappa_G=\gamma_G=1/192$). (a)~Certified band for $\log 2 - R_2^G(M)$ matching the exact asymptotic slope $M^{-1/2}e^{-\kappa_G M}$. (b)~Analytically certified lower and upper bounds on $\Reg_G(M)$ (labeled $\Gamma_G(M)$ in the figure), illustrating strict positivity, interior peaking ($\ge 0.0334$ at $M=35$), and vanishing at both extremes.}
\label{fig:fixedK}
\end{figure}

\section{Sharp Poisson Asymptotics and Parametric Redundancy}\label{sec:poisson}

Throughout this section we fix $0<U<\infty$ and $r\in(0,\infty)\setminus\{1\}$, and study $R(M,\Tcal,r)$ as $M\to\infty$ when the number of looks grows with $M$ or monitoring is continuous on $(0,U]$.

\subsection{Master Theorems and Variational Phase Transition}

Define the interpolation kernel $H_d:[0,\infty)\to[0,\infty)$ by
\begin{equation}\label{eq:Hd-def}
G(z)=2\Phi(z/2)-1,\qquad
H_d(z)=\frac{G(dz)}{d}=z\int_{-1/2}^{1/2}\phi(dzt)\dd t\quad(d>0),\qquad
H_0(z)=\frac{z}{\sqrt{2\pi}}.
\end{equation}
Note that $0\le H_d(z)\le H_0(z)$ and $H_d(z)\uparrow H_0(z)$ as $d\downarrow 0$. Using the Poisson helper functions $c(u),h(u),v(u)$ from \eqref{eq:poisson-helpers}, set
\begin{equation}\label{eq:Cd-def}
D(x)=\{0<u<U: xc(u)<1\},\qquad
C_d(U,r)=\sup_{x>0}\int_{D(x)} H_d(\sqrt{x}\,v(u))\dd u\qquad (d\ge 0),
\end{equation}
and write $C(U,r)=C_0(U,r)=\frac{1}{\sqrt{2\pi}}\sup_{x>0}\sqrt{x}\int_{D(x)}v(u)\dd u$. Because $D(x)$ is empty for $x\ge 1/c_-$ and all of $(0,U)$ for $x<1/c_+$ (where $c_-=\min_{[0,U]}c$, $c_+=\max_{[0,U]}c$), the objective extends continuously to $0$ at $x=0$ and attains a strictly positive finite supremum.

\begin{theorem}[Critical Poisson monitoring grid]\label{thm:poisson-grid}
Let $\Delta_M>0$, $K_M=\lfloor U/\Delta_M\rfloor$, and $\Tcal_M=\{j\Delta_M:1\le j\le K_M\}$. If $\sqrt{M}\,\Delta_M\to d\in(0,\infty)$, then
\begin{equation}\label{eq:poisson-grid}
R(M,\Tcal_M,r) = \tfrac{1}{2}\log M + \log C_d(U,r) + o(1).
\end{equation}
\end{theorem}

\begin{theorem}[Continuous-time Poisson monitoring]\label{thm:poisson-cont}
Under \eqref{eq:validity} on $\Tcal=(0,U]$,
\begin{equation}\label{eq:poisson-cont}
R(M,(0,U],r) = \tfrac{1}{2}\log M + \log C(U,r) + o(1).
\end{equation}
\end{theorem}

\begin{corollary}[Sparse and dense outer grid regimes]\label{cor:poisson-outer}
For the equally spaced grids $\Tcal_M$ (assumed nonempty for large $M$),
\begin{equation}\label{eq:poisson-outer}
\begin{aligned}
K_M/\sqrt{M}\to 0 &\quad\Longrightarrow\quad R(M,\Tcal_M,r) = \log K_M + o(1),\\
K_M/\sqrt{M}\to \infty &\quad\Longrightarrow\quad R(M,\Tcal_M,r) = \tfrac{1}{2}\log M + \log C(U,r) + o(1).
\end{aligned}
\end{equation}
\end{corollary}

The continuous variational constant $C(U,r)$ admits an exact closed-form characterization exhibiting a phase transition for $r>1$. Let $I(s,t):=\int_s^t v(u)\dd u$ for $0\le s\le t\le U$. Substituting $y=\sqrt{1+u}$ gives
\begin{equation}\label{eq:I-closed-form}
I(s,t) = \begin{cases}
2k\!\left[\arctan\!\left(\dfrac{\sqrt{1+t}}{k}\right)-\arctan\!\left(\dfrac{\sqrt{1+s}}{k}\right)\right], & r<1,\; k=\sqrt{(1-r)/r},\\[10pt]
2k\!\left[\artanh\!\left(\dfrac{k}{\sqrt{1+s}}\right)-\artanh\!\left(\dfrac{k}{\sqrt{1+t}}\right)\right], & r>1,\; k=\sqrt{1-1/r}.
\end{cases}
\end{equation}

\begin{proposition}[Exact variational optimizer and phase transition]\label{prop:var-opt}
The maximizer $x_*$ in \eqref{eq:Cd-def} for $d=0$ is unique.
\begin{enumerate}[label=(\roman*),leftmargin=1.8em]
\item For $0<r<1$, $x_*=1/c(U)$ and $C(U,r)=I(0,U)/\sqrt{2\pi c(U)}$.
\item For $r>1$,
\begin{equation}\label{eq:phase-criterion}
\begin{aligned}
I(0,U)\le 2 &\quad\Longrightarrow\quad x_*=1,\quad C(U,r)=I(0,U)/\sqrt{2\pi},\\
I(0,U)>2 &\quad\Longrightarrow\quad x_*=1/c(s_*)>1,\quad C(U,r)=I(s_*,U)/\sqrt{2\pi c(s_*)},
\end{aligned}
\end{equation}
where $s_*\in(0,U)$ is the unique solution of $I(s_*,U)=2\sqrt{1+s_*}$.
\end{enumerate}
For every fixed $U>0$ there is a unique critical threshold $r_{\mathrm{crit}}(U)>1$ solving $I(0,U)=2$, decreasing continuously from $+\infty$ (as $U\to 0$) to $r_{\mathrm{crit}}(\infty)=(1-k_\infty^2)^{-1}\approx 3.276718$, where $k_\infty\artanh(k_\infty)=1$. At $U=1$, $r_{\mathrm{crit}}(1)\approx 10.971441$, $C(1,0.5)\approx 0.117412$, and $C(1,2)\approx 0.187349$.
\end{proposition}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_poisson_phase_and_transition.pdf}
\caption{Poisson critical-grid transition and continuous variational phase diagram. (a)~Asymptotic prefactor $C_d(1,r)$ versus grid scale $d=\lim\sqrt{M}\,\Delta_M$ for $r=0.5$ and $r=2.0$, together with exact finite-$\lambda$ dynamic-programming Snell values $\eta(\lambda)/\sqrt{\lambda}$ ($r=2$, where $x_*=1$) and the sparse asymptote $U/d$. (b)~Proposition~\ref{prop:var-opt} phase diagram in $(U,r)$ space separated by the curve $I(0,U)=2$.}
\label{fig:poisson-phase}
\end{figure}

\begin{proof}[Proof of Proposition~\ref{prop:var-opt}]
Drop the factor $\phi(0)=(2\pi)^{-1/2}$. When $0<r<1$, $c$ increases from $1$ to $c(U)$, so the objective increases strictly on $(0,1/c(U)]$ and vanishes on $[1,\infty)$. On the truncated range $x=1/c(s)$ ($0<s<U$), the objective is $I(0,s)/\sqrt{c(s)}$, whose derivative in $s$ is
\[
\frac{h(s)}{\sqrt{c(s)}}\left(\sqrt{1+s}-\tfrac{1}{2}I(0,s)\right)>0,
\]
because $v(u)=(1-r)/(\sqrt{1+u}(1+ru))<1/\sqrt{1+u}$ implies $I(0,s)<2(\sqrt{1+s}-1)<2\sqrt{1+s}$. Hence $s=U$ ($x_*=1/c(U)$) is the unique maximizer.

When $r>1$, $c$ decreases from $1$ to $c(U)$, so the objective increases strictly on $(0,1]$ and vanishes on $[1/c(U),\infty)$. Parameterizing $[1,1/c(U)]$ by $x=1/c(s)$ ($s\in[0,U]$) gives $I(s,U)/\sqrt{c(s)}$ with derivative
\[
\frac{h(s)}{\sqrt{c(s)}}\left(\tfrac{1}{2}I(s,U)-\sqrt{1+s}\right).
\]
The factor $\psi(s):=\tfrac{1}{2}I(s,U)-\sqrt{1+s}$ satisfies $\psi'(s)=-v(s)/2 - (2\sqrt{1+s})^{-1}<0$ and $\psi(U)=-\sqrt{1+U}<0$. Thus if $\psi(0)\le 0$ ($I(0,U)\le 2$), the unique maximizer is $s=0$ ($x_*=1$); if $\psi(0)>0$, $\psi$ has a unique zero $s_*\in(0,U)$ maximizing the objective strictly. For fixed $U>0$ with $Y=\sqrt{1+U}>1$, $\frac{\dd}{\dd k}[\artanh k-\artanh(k/Y)]=(1-k^2)^{-1}-Y(Y^2-k^2)^{-1}>0$, so $I(0,U)$ increases continuously from $0$ to $\infty$ on $r\in(1,\infty)$, giving a unique $r_{\mathrm{crit}}(U)$.
\end{proof}

\subsection{Parametric Redundancy, Jeffreys Arc Length, and Extensions}\label{sec:redundancy}

Theorem~\ref{thm:poisson-cont} (and Theorem~\ref{thm:gaussian-master} below) admits a direct information-theoretic interpretation connecting sequential anytime validity to classical parametric redundancy \citep{shtarkov1987universal,clarke1990information,clarke1994jeffreys,rissanen1996fisher,xie2000asymptotic,grunwald2007minimum}.

\begin{proposition}[Fisher/Jeffreys arc-length interpretation of the look curve]\label{prop:jeffreys}
Fix a null parameter $\lambda = xM$ (Poisson) or $\nu\in\R$ (Gaussian), and consider the one-dimensional parametric family of aligned alternative path laws indexed by the monitoring look $u\in(0,U]$:
\[
  \mathcal{Q}_{\lambda}^{\mathrm{Pois}} = \bigl\{Q_{\lambda c(u)}|_{\F_u} : u \in D(x)\bigr\},
  \qquad
  \mathcal{Q}_{\nu}^{\mathrm{Gauss}} = \bigl\{Q_{\nu - w(u)\sqrt{M}}|_{\F_u} : u \in (0,U]\bigr\}.
\]
At any look $u$, the local Fisher information with respect to the look parameter $u$ of the aligned marginal law of the sufficient statistic $S_u$ (equivalently, the local Hellinger speed $\lim_{\delta\to 0}\delta^{-2}\cdot 8H^2(Q^{\mathrm{align}}_{u}, Q^{\mathrm{align}}_{u+\delta}|_{\F_u})$) equals
\begin{align*}
  I_{\mathrm{Fish}}^{\mathrm{Pois}}(u;\lambda) &= \lambda\,b(u)\bigl[(\log c(u))'\bigr]^2 = M x\,v(u)^2, \\
  I_{\mathrm{Fish}}^{\mathrm{Gauss}}(u;M) &= M\,b(u)[w'(u)]^2 = M\,v_G(u)^2.
\end{align*}
Consequently, the continuous-time minimax regret in Theorems~\ref{thm:poisson-cont} and~\ref{thm:gaussian-master} coincides with \citet{rissanen1996fisher}'s and \citet{shtarkov1987universal}'s pointwise minimax regret formula $\tfrac{1}{2}\log\frac{M}{2\pi} + \log\int \sqrt{I_1(u)}\dd u$ (with $I_1(u)=x\,v(u)^2$ or $v_G(u)^2$), maximized over the worst-case null scale $x>0$:
\begin{equation}\label{eq:jeffreys-redundancy}
\begin{aligned}
  R(M,(0,U],r) &= \sup_{x>0}\log\!\left(\int_{D(x)}\sqrt{\frac{I_{\mathrm{Fish}}^{\mathrm{Pois}}(u;xM)}{2\pi}}\dd u\right) + o(1), \\
  R^G(M,\mathcal{C}_U) &= \log\!\left(\int_0^U \sqrt{\frac{I_{\mathrm{Fish}}^{\mathrm{Gauss}}(u;M)}{2\pi}}\dd u\right) + o(1).
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
In the Poisson model at fixed $\lambda=xM$, the aligned alternative $Q_{\lambda c(u+\delta)}$ restricted to $\F_u$ tilts $P_\lambda$ by $S_u$ with Poisson mean $m'(u+\delta)=\lambda b(u)c(u+\delta)/c(u)$ versus $m(u)=\lambda b(u)$ under $Q_{\lambda c(u)}$. Since the Fisher information of $\Pois(\mu)$ with respect to $\mu$ is $1/\mu$, the chain rule gives $I_{\mathrm{Fish}}^{\mathrm{Pois}}(u;\lambda) = m(u)^{-1}(\partial_\delta m'(u+\delta)|_{\delta=0})^2 = \lambda b(u) [(\log c(u))']^2 = Mx\,v(u)^2$. In the Gaussian model, $S_u\sim N(b(u)\nu - b(u)(w(u+\delta)-w(u))\sqrt{M},\, b(u))$, whose Fisher information in $\delta$ at $0$ is $b(u)^{-1}(b(u)w'(u)\sqrt{M})^2 = M b(u)^{-3} = M v_G(u)^2$. Substituting into \eqref{eq:Cd-def} and \eqref{eq:CdG-def} yields \eqref{eq:jeffreys-redundancy}.
\end{proof}

\paragraph{Pointwise Rissanen--Shtarkov ($2\pi$) versus expected Clarke--Barron ($2\pi e$) constants.}
A subtle and informative distinction emerges in \eqref{eq:jeffreys-redundancy}: whereas classical \citet{clarke1990information,clarke1994jeffreys} minimax \emph{expected} redundancy carries the constant $\tfrac{1}{2}\log\frac{M}{2\pi e} + \log\int\sqrt{I_1}$ (smaller by $\tfrac{1}{2}\log e = 0.5\text{ nat}$), \citet{shtarkov1987universal} and \citet{rissanen1996fisher} minimax \emph{pointwise} regret carries $\tfrac{1}{2}\log\frac{M}{2\pi} + \log\int\sqrt{I_1}$ with no $e$. Even though our regret \eqref{eq:regret-defs} is defined in expectation, the optional-stopping adversary acts as a data-dependent maximizer over the look parameter $u$ (stopped at the first-entry look matching the observed path), elevating the exact constant by $\tfrac{1}{2}\log e$ onto the pointwise Rissanen--Shtarkov scale. Establishing directly whether $C(U,r)$ equals the limit of a normalized maximum-likelihood (Shtarkov) sum over stopping times remains an intriguing open problem.

\paragraph{Operational meaning of the $I(0,U)=2$ phase transition.}
In the Poisson model, the cap $\theta\le M$ restricts which looks are active under a given null rate $\lambda=xM$: look $u$ aligns with $\theta = \lambda c(u) = xM c(u)$, which stays within the cap iff $u\in D(x)$. When $r>1$, $c(u)=(1+u)/(1+ru)$ decreases in $u$. Raising the null scale $x$ above $1$ increases the Fisher-information amplitude $\sqrt{x}$ uniformly across surviving looks, at the cost of truncating an initial monitoring segment $(0,s_*)$ where $xc(u)>1$ (suppressed by the baseline gate $A_M$). Proposition~\ref{prop:var-opt} shows that when the total Jeffreys length $I(0,U)\le 2$, no truncation pays off and the worst-case null sits at the cap $x_*=1$; once $I(0,U)>2$, the Fisher gain $\sqrt{x_*}$ outweighs the lost early arc length $I(0,s_*)$, pushing the worst-case null strictly above the cap to $x_*=1/c(s_*)>1$ (Figure~\ref{fig:poisson-phase}(b)).

\begin{remark}[Unknown effect size $r$ and $M$-free pointwise adaptive regret]\label{rem:extensions}
Two important modeling assumptions merit explicit discussion:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
  \item \emph{Unknown effect size ($r$ in Poisson, $m$ in Gaussian).} Throughout Sections~\ref{sec:structural}--\ref{sec:gaussian-nef}, the shift map ($r$, $m$, or $g$) is known. In pharmacovigilance applications \citep{li2010conditional,kulldorff2011maximized}, $r>1$ is typically unknown inside a compact range $[r_0,r_1]\subset(1,\infty)$. Under our parametric-redundancy lens (Proposition~\ref{prop:jeffreys}), unknown $(u,r)$ induces a two-dimensional family of aligned alternatives for each fixed null $\lambda$ (or equivalently, universal inference over both $\theta$ and $r$ incurs a two-parameter Laplace volume penalty). We conjecture that minimax regret relative to the known-$r$ fixed-look num\'eraires then scales as $\tfrac{2}{2}\log M + O(1) = \log M + O(1)$, whereas regret relative to a composite-$r$ fixed-look num\'eraire retains $\tfrac{1}{2}\log M$ because the $r$-dimension is already paid in the fixed-look benchmark.
  \item \emph{Necessity of the cap $\theta\le M$ and $M$-free pointwise adaptive regret (sketch).} In the Poisson model, removing the cap $\theta\le M$ makes $R(\infty,(0,U],r)=+\infty$ (since $\tfrac{1}{2}\log M\to\infty$), and our minimax-optimal gated Snell e-process depends on $M$ through the gate $A_M=\{X\le(1+\epsilon)M\}$. If an analyst instead seeks an \emph{$M$-free} e-process achieving small pointwise regret at every $\theta\ge 1$ simultaneously, a heuristic dyadic stitching mixes gated e-processes $E_u^{(j)}$ with caps $M_j = 2^j$ ($j\ge 1$) and weights $w_j = 6/(\pi^2 j^2)$: selecting the smallest $j$ with $\theta \le 2^j$ gives $\tfrac{1}{2}\log M_j \le \tfrac{1}{2}\log(2\theta)$ and $-\log w_j = 2\log\log_2\theta + O(1)$, suggesting pointwise regret $\tfrac{1}{2}\log\theta + 2\log\log\theta + O(1)$. Whether the exact sharp additive constant $\tfrac{1}{2}\log\theta + \log C(U,r) + o(1)$ is simultaneously achievable by a single $M$-free e-process remains an open question closely tied to Robbins--Siegmund iterated-logarithm mixing \citep{robbins1970statistical,robbins1970boundary}.
\end{enumerate}
\end{remark}

\subsection{Elementary Estimates and Universal Cap Localization}

Write $p_m(k)=e^{-m}m^k/k!$. If $Y$ is Poisson or binomial with mean $m>0$, $\E[e^{t(Y-m)}]\le \exp\{m(e^t-1-t)\}$ yields
\begin{equation}\label{eq:pois-conc}
\Prob(|Y-m|\ge s)\le 2\exp\!\left(-\frac{s^2}{2(m+s)}\right)\quad(s>0),\qquad
\Prob(Y\le m-s)\le e^{-s^2/(2m)}\quad(0\le s\le m).
\end{equation}
Let $W_n$ have Gamma density $e^{-w}w^n/n!$ on $(0,\infty)$. Dominated convergence of $(W_n-n)/\sqrt{n}$ gives uniform normal convergence $\sup_z|\Prob((W_n-n)/\sqrt{n}\le z)-\Phi(z)|\to 0$ and $\sqrt{n}\,p_n(n)\to \phi(0)$ as $n\to\infty$. Since $\Prob(\Pois(m)\le k)=\Prob(W_k\ge m)$, we obtain for every fixed $A<\infty$ as $m\to\infty$:
\begin{equation}\label{eq:pois-normal}
\begin{aligned}
\Prob(\Pois(m)\le k)&=\Phi\!\left(\frac{k-m}{\sqrt{m}}\right)+o(1)\qquad\text{uniformly for }|k-m|\le A\sqrt{m},\\
\E[(\Pois(m)-m)_+]&=\E[(m-\Pois(m))_+]=m\,p_m(\lfloor m\rfloor)=\sqrt{m}\,(\phi(0)+o(1)),\\
\TV(\Pois(m),\Pois(m'))&=G\!\left(\frac{|m'-m|}{\sqrt{m}}\right)+o(1)\qquad\text{uniformly for }|m'-m|\le A\sqrt{m},
\end{aligned}
\end{equation}
along with the global Hellinger bound $\TV(\Pois(m),\Pois(m'))\le |\sqrt{m}-\sqrt{m'}|$.

\paragraph{Gated localization.}
Fix $\epsilon>0$ and define the baseline gate $A_M=\{X\le (1+\epsilon)M\}$ and
\begin{equation}\label{eq:LM-gate}
L_M(\Tcal)=\sup_{\lambda>0}\sup_{\tau\in\Tcal}\E_{P_\lambda}[\ind_{A_M}B_\tau].
\end{equation}
Whenever $L_M(\Tcal)<\infty$, the parameter-free process $E_u=(1+\ind_{A_M}B_u)/(1+L_M(\Tcal))$ is valid \citep[Proposition~1(iii)]{corenflos2026iterated}. On $A_M$ its loss is at most $\log(1+L_M)$; on $A_M^c$, $\Prob_{Q_\theta}(A_M^c)\le \exp(-\epsilon^2 M/[2(1+\epsilon)])$ uniformly for $\theta\le M$ by \eqref{eq:pois-conc}, and $|\log B_u|\le C_r S_U$. Cauchy--Schwarz gives
\begin{equation}\label{eq:gate-risk}
R(M,\Tcal,r)\le \log(1+L_M(\Tcal))+o(1),
\end{equation}
with $o(1)$ uniform over all schedules. Putting $x=\lambda/M$, the lower-tail bound in \eqref{eq:pois-conc} yields
\begin{equation}\label{eq:gate-tail}
Q_{\lambda c(u)}(A_M)\le e^{-\kappa_\epsilon M x c(u)}\qquad\text{whenever }xc(u)\ge 1+2\epsilon,\quad
\kappa_\epsilon=\tfrac{1}{2}\!\left(\frac{\epsilon}{1+2\epsilon}\right)^2.
\end{equation}
Furthermore, by concavity of $G$ on $[0,\infty)$ ($H_d(kz)\le kH_d(z)$ for $k\ge 1$), substituting $x=(1+2\epsilon)y$ yields
\begin{equation}\label{eq:enlarged-region}
\sup_{x>0}\int_{\{xc(u)<1+2\epsilon\}}H_d(\sqrt{x}\,v(u))\dd u \le \sqrt{1+2\epsilon}\,C_d(U,r)\qquad (d\ge 0).
\end{equation}

\subsection{Proof of Theorem~\ref{thm:poisson-grid} (Critical Grid)}

Set $\Delta=\Delta_M$, $K=K_M$, $u_j=j\Delta$, $d_M=\sqrt{M}\,\Delta\to d\in(0,\infty)$.

\paragraph{Upper bound.}
Telescoping $\ind_{A_M}B_\tau=\ind_{A_M}B_1+\sum_{j=1}^{K-1}\ind_{A_M}\ind_{\{\tau>u_j\}}(B_{j+1}-B_j)$ and discarding negative conditional increments gives $\E_{P_\lambda}[\ind_{A_M}B_\tau]\le 1+\sum_{j=1}^{K-1}D_j$, where
\[
D_j=\E_{P_\lambda}\!\left[\ind_{A_M}\big(\E_{P_\lambda}[B_{j+1}\mid\F_{u_j}]-B_j\big)_+\right]
\le \min\!\big\{\TV(\Pois(m'_j),\Pois(m_j)),\,Q_{\lambda c_{j+1}}(A_M)\big\},
\]
with $m_j=\lambda b_j$ and $m'_j=\lambda b_j c_{j+1}/c_j$. Put $x=\lambda/M$.
\begin{itemize}[leftmargin=1.5em]
\item \emph{Small $x\le\alpha$:} The Hellinger bound gives $D_j\le C_1\sqrt{\lambda}\,\Delta$, so $M^{-1/2}(1+\sum D_j)\le M^{-1/2}+C_1 U\sqrt{\alpha}$.
\item \emph{Large $x\ge L>(1+2\epsilon)/c_-$:} By \eqref{eq:gate-tail}, $M^{-1/2}(1+\sum D_j)\le M^{-1/2}+(K/\sqrt{M})e^{-\kappa_\epsilon MLc_-}\to 0$ uniformly.
\item \emph{Intermediate $x\in[\alpha,L]$:} Taylor expansion gives $|m'_j-m_j|/\sqrt{m_j}=d\sqrt{x}\,v_j+o(1)$ uniformly. Using \eqref{eq:gate-tail} for $xc_{j+1}\ge 1+2\epsilon$ and \eqref{eq:pois-normal} for $xc_{j+1}<1+2\epsilon$ yields uniformly on $[\alpha,L]$
\[
\frac{1}{\sqrt{M}}\sum_{j=1}^{K-1} D_j \le \int_{\{xc(u)<1+2\epsilon\}} H_d(\sqrt{x}\,v(u))\dd u + o(1),
\]
where the Riemann error vanishes uniformly because $G(d\sqrt{x}\,v(u))$ has a uniform Lipschitz constant and at most two grid cells intersect the level set $xc(u)=1+2\epsilon$.
\end{itemize}
Combining the three ranges, letting $\alpha\downarrow 0$, applying \eqref{eq:enlarged-region} and \eqref{eq:gate-risk}, and letting $\epsilon\downarrow 0$ proves the upper bound of \eqref{eq:poisson-grid}.

\paragraph{Lower bound (causal mixture of first-entry rules).}
Fix $x>0$ with $|D(x)|>0$ and a closed subinterval $I=[a_0,a_1]\subset D(x)$ of positive length. Choose $\beta>0$, $\zeta\in(0,1)$, and $\rho\in(0,1)$ so that $J=[l,L]=[x-\beta,x+\beta]\subset(0,\infty)$ satisfies $Lc(u)<1$ on $I$, and let $J'=[x-(1-\zeta)\beta,x+(1-\zeta)\beta]$ with margin $\gamma=\zeta\beta$. Set $\Jcal_M=\{j:u_j\in I\}$, $F_j=G((1-\rho)d\sqrt{l}\,v_j)\ge F_*>0$, $W_M=\sum_{j\in\Jcal_M}F_j$, and $p_j=F_j/W_M$; then $W_M/\sqrt{M}\to d^{-1}\int_I G((1-\rho)d\sqrt{l}\,v(u))\dd u > 0$.

On the disjoint union of prefix spaces $\bigsqcup_{j\in\Jcal_M}(\{j\}\times\Omega_j)$, define the comparison probability $\Qsf$ by drawing $j\sim p_j$, $\ell_0\sim\Unif(J')$, and path $\sim Q_{M\ell_0 c_j}$. For each $\ell\in J$, define the causal stopping time $\tau_\ell$ as the first $j\in\Jcal_M$ for which $\ell\in\Wcal_j:=\{\ell>0:|Z_j-\ell|\le w_j\ell\}$ (defaulting to $\max\Jcal_M$), where $Z_j=S_j/(Mb_j)$ and $w_j=\tfrac{1}{2}(1-\rho)h_j\Delta$. Form the stopped-measure mixture $\Vsf_0$ by integrating $\E_{P_{M\ell}}[\ind_{\{\tau_\ell=u_j\}}B_j\ind_F]$ over $\ell\sim\Unif(J)$, and set $\Vsf=(1-M^{-1})\Vsf_0+M^{-1}\Qsf$. By stopped-null duality \citep{koolen2022log,corenflos2026iterated}, every valid $E$ satisfies $\int (E/B)\dd\Vsf\le 1$, so with $D=\dd\Vsf/\dd\Qsf\ge M^{-1}$, Jensen's inequality gives
\begin{equation}\label{eq:stopped-measure-lb}
\sup_{j,\theta\le M}\E_{Q_\theta}[-\log(E_{u_j}/B_j)] \ge \int \log D\dd\Qsf.
\end{equation}
On component $j$, the density of $Q_{M\ell c_j}$ relative to a fixed reference null is proportional in $\ell$ to $k_j(\ell)=\ell^{S_j}e^{-Mb_j\ell}$ (since $f_j c_j=b_j$), yielding the pathwise lower bound
\begin{equation}\label{eq:D-pathwise}
D \ge M^{-1} + (1-M^{-1})\frac{|J'|}{|J|\,p_j}
\frac{\int_{(J\cap\Wcal_j)\setminus\bigcup_{i\in\Jcal_M,i<j}\Wcal_i} k_j(\ell)\dd\ell}{\int_{J'} k_j(\ell)\dd\ell}.
\end{equation}

We simultaneously exclude all earlier windows on the central event $\mathcal{B}_j=\{l+\gamma/2\le Z_j\le L-\gamma/2\}$. Since $S_j\sim\Pois(Mb_j\ell_0)$ under $\Qsf$ given $(j,\ell_0)$, \eqref{eq:pois-conc} gives $\Qsf(\mathcal{B}_j^c)\le 2e^{-c_0 M}$ with $c_0=(\gamma/2)^2/[2(L+\gamma/2)]$, and on $\mathcal{B}_j$ we have $\Wcal_j=[Z_j/(1+w_j),Z_j/(1-w_j)]\subset J$ for large $M$. For $i<j$ with $s=u_j-u_i\ge\Delta$ and $q=c_j/c_i$, conditional on $S_j=n$ we have $S_i\sim\Bin(n,f_i/f_j)$ and $\E[Z_i\mid S_j]=qZ_j$. Setting $A=\|c''\|_\infty/(2c_-)$ and $B=h_+\|c'\|_\infty/c_-+\|h'\|_\infty$, Taylor expansion gives $|q-1|-w_i-qw_j \ge \rho h_- s - (A+B/2)s^2$ for small $s\le s_0$, while monotonicity of $c$ gives a linear lower bound for $s\ge s_0$; hence $|q-1|-w_i-qw_j\ge k_0 s$ uniformly for $0<\Delta\le\Delta_0$ with a constant $k_0>0$. Consequently, on $\mathcal{B}_j\cap\{\Wcal_i\cap\Wcal_j\neq\varnothing\}$, there exists $\ell\ge l$ satisfying both window inequalities, forcing $|Z_i-qZ_j|\ge l k_0 s$ and hence forcing the binomial increment $S_j-S_i$ (of conditional mean $nrs/f_j\le M(1+U)Lrs$) to deviate by at least $Mlk_0 s$. By \eqref{eq:pois-conc}, this conditional probability is at most $2e^{-c_1 Ms}$ with $c_1=(lk_0)^2/[2((1+U)Lr+lk_0)]>0$. Summing over $j-i\ge 1$ shows that $\Gcal_j:=\mathcal{B}_j\cap\bigcap_{i<j}\{\Wcal_i\cap\Wcal_j=\varnothing\}$ fails with probability at most $e_M=2e^{-c_0 M}+2e^{-c_1 M\Delta}/(1-e^{-c_1 M\Delta})$, which satisfies $e_M\log M\to 0$ because $M\Delta=d_M\sqrt{M}$.

On $\Gcal_j$, enlarging the denominator of \eqref{eq:D-pathwise} to $(0,\infty)$ leaves the exact Gamma mass $\Prob(W_n\in[n/(1+w_j),n/(1-w_j)])$ with $n=S_j\ge Ml$ and $z=Z_j\in[l,L]$. In standardized coordinates $(W_n-n)/\sqrt{n}$, the endpoints are $-\sqrt{n}\,w_j/(1+w_j)$ and $\sqrt{n}\,w_j/(1-w_j)$ with $\sqrt{n}\,w_j=\tfrac{1}{2}(1-\rho)d_M\sqrt{z}\,v_j$. Uniform normal convergence of $W_n$ gives probability $G((1-\rho)d\sqrt{z}\,v_j)+o(1)\ge F_j(1-\delta_M)$ uniformly on $\Gcal_j$ with deterministic $\delta_M\downarrow 0$. Thus $D\ge D_M^*:=(1-M^{-1})(1-\zeta)(1-\delta_M)W_M$ on $\Gcal_j$ and $D\ge M^{-1}$ elsewhere. Since $\log D_M^* = \tfrac{1}{2}\log M + O(1)$ and $e_M\log M\to 0$, \eqref{eq:stopped-measure-lb} gives $R(M,\Tcal_M,r)\ge \log W_M + \log(1-\zeta) + o(1)$. Subtracting $\tfrac{1}{2}\log M$, taking $\liminf$, letting $\rho\downarrow 0$, $\beta\downarrow 0$, $\zeta\downarrow 0$, exhausting $D(x)$ by closed $I$, and taking the supremum over $x$ proves Theorem~\ref{thm:poisson-grid}. \qed

\subsection{Proofs of Theorem~\ref{thm:poisson-cont} and Corollary~\ref{cor:poisson-outer}}

\begin{proof}[Proof of Theorem~\ref{thm:poisson-cont}]
\emph{Upper bound.} Between jumps $B'_u=B_u S_u g(u)$ and each jump multiplies $B_{u-}$ by $rc(u)=1-b(u)g(u)$, giving the semimartingale decomposition
\[
\dd B_u = B_{u-}(rc(u)-1)(\dd N_u-\lambda\dd u) + B_{u-}g(u)(S_{u-}-\lambda b(u))\dd u.
\]
Using $B_u\le K_0^{S_U}$ ($K_0=\max\{c_+,rc_+,1\}+1$) and dominated convergence of left-endpoint simple approximations, the compensated martingale integral has mean zero at every stopping time $\tau\le U$. Discarding negative drift and using \eqref{eq:poisson-numeraire} yields
\[
\E_{P_\lambda}[\ind_{A_M}B_\tau] \le 1 + \int_0^U h(u)\,\E_{Q_{\lambda c(u)}}\!\left[\ind_{A_M}\{\sgn(g(u))(S_u-\lambda b(u))\}_+\right]\dd u.
\]
Splitting $x=\lambda/M$ into $x\le\alpha$, the region $xc(u)\ge 1+2\epsilon$ (controlled by Cauchy--Schwarz and \eqref{eq:gate-tail}), and $x\ge\alpha$, $xc(u)<1+2\epsilon$ (controlled by \eqref{eq:pois-normal}), and then letting $\alpha\downarrow 0$ and $\epsilon\downarrow 0$ via \eqref{eq:enlarged-region} and \eqref{eq:gate-risk} yields $\limsup(R(M,(0,U],r)-\tfrac{1}{2}\log M)\le \log C(U,r)$.

\emph{Lower bound.} For every fixed $d>0$, restricting $(0,U]$ to the grid $\Delta_M=d/\sqrt{M}$ and applying Theorem~\ref{thm:poisson-grid} gives $\liminf(R(M,(0,U],r)-\tfrac{1}{2}\log M)\ge \log C_d(U,r)$. Since $H_d\uparrow H_0$ as $d\downarrow 0$, $C_d(U,r)\uparrow C(U,r)$, completing the proof.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:poisson-outer}]
For sparse grids ($K_M/\sqrt{M}\to 0$), $E_u=B_u/K_M$ gives $R\le \log K_M$. For the lower bound, apply Theorem~\ref{thm:alignment-fixedK}(i) at $\lambda_*=M/c_+$ with $Z=X$ and uniform prior on $\{1,\dots,K_M\}$ to get $R\ge \log K_M - H(J_0\mid X)$. Letting $\widehat J$ minimize $|X-\theta_j|$, $|\theta_j-\theta_i|\ge m_0 M\Delta_M|j-i|$ gives $s_M:=\E|\widehat J-J_0|\le 2/(m_0\sqrt{M}\,\Delta_M)\to 0$. Comparing $J_0-\widehat J$ against the two-sided geometric law $(1-q)q^{|k|}/(1+q)$ with $q=\sqrt{s_M}$ yields $H(J_0\mid X)\le \log\frac{1+q}{1-q}+s_M\log(1/q)\to 0$. For dense grids ($K_M/\sqrt{M}\to\infty$), Theorem~\ref{thm:poisson-cont} gives the upper bound; for any fixed $d>0$, taking the subgrid of spacing $m_M\Delta_M$ with $m_M=\lfloor d/(\sqrt{M}\,\Delta_M)\rfloor$ gives $\liminf(R-\tfrac{1}{2}\log M)\ge \log C_d(U,r)$ by Theorem~\ref{thm:poisson-grid}, and letting $d\downarrow 0$ matches $\log C(U,r)$.
\end{proof}

\section{Gaussian Shifts, Natural Exponential Families, and Non-Convexity}\label{sec:gaussian-nef}

We now show that the half-logarithmic baseline-information price holds with an exact non-asymptotic bound in the Gaussian shift experiment (uniformly over all horizons $0<U\le\infty$) and extends at the rate $\tfrac{1}{2}\log n+O(1)$ to all one-dimensional natural exponential families without steepness or MLE-existence assumptions, whereas a global KL near-tie on a disconnected parameter space can break the $O(1)$ point-vs.-composite benchmark equivalence.

\subsection{Gaussian Finite-Baseline Shift: Non-Asymptotic and Sharp Asymptotic Bounds}

Using $b(u)=1+u$, $w(u)=u/b(u)$, $h_G(u)=b(u)^{-2}$, $v_G(u)=b(u)^{-3/2}$, and $H_d$ from \eqref{eq:Hd-def}, define for $0<U\le\infty$ and $d\ge 0$:
\begin{equation}\label{eq:CdG-def}
C_d^G(U) = \int_0^U H_d(v_G(u))\dd u,
\qquad
C_0^G(U) = \sqrt{\frac{2}{\pi}}\left(1-\frac{1}{\sqrt{1+U}}\right),
\end{equation}
with $(1+\infty)^{-1/2}=0$, so $C_0^G(\infty)=\sqrt{2/\pi}\approx 0.797885$ and $C_0^G(1)\approx 0.233695$. Write $\mathcal{C}_U=(0,U]$ ($U<\infty$) and $\mathcal{C}_\infty=(0,\infty)$, imposing \eqref{eq:validity} on almost surely finite stopping times (or allowing an optional terminal look at $\infty$ via $B_\infty=\exp\{m(\lim_{u\to\infty}Y_u/u - X)-M/2\}$).

\begin{theorem}[Gaussian finite-baseline shift]\label{thm:gaussian-master}
For every $M>0$ and every $0<U\le\infty$,
\begin{equation}\label{eq:gaussian-nonasymp}
R^G(M,\mathcal{C}_U) \le \log\!\left(1+\sqrt{\frac{2M}{\pi}}\Bigl(1-\frac{1}{\sqrt{1+U}}\Bigr)\right).
\end{equation}
In particular, for any fixed $M>0$, $R^G(M,\mathcal{C}_U)\le \log(1+\sqrt{2M/\pi})=O(1)$ uniformly across all $0<U\le\infty$. For fixed $0<U\le\infty$, as $M\to\infty$ (with $m=\sqrt{M}$),
\begin{equation}\label{eq:gaussian-cont}
R^G(M,\mathcal{C}_U) = \tfrac{1}{2}\log M + \log C_0^G(U) + o(1),
\end{equation}
which remains valid when an optional terminal look at $u=\infty$ is adjoined to $\mathcal{C}_\infty$. On equally spaced grids $\Tcal_M=\{j\Delta_M:1\le j\le K_M\}$ with $K_M=\lfloor U/\Delta_M\rfloor$ ($0<U<\infty$),
\begin{equation}\label{eq:gaussian-grid}
\begin{aligned}
m\Delta_M\to d\in(0,\infty) &\quad\Longrightarrow\quad R^G(M,\Tcal_M)=\tfrac{1}{2}\log M+\log C_d^G(U)+o(1),\\
K_M/m\to 0 &\quad\Longrightarrow\quad R^G(M,\Tcal_M)=\log K_M+o(1),\\
K_M/m\to\infty &\quad\Longrightarrow\quad R^G(M,\Tcal_M)=\tfrac{1}{2}\log M+\log C_0^G(U)+o(1),
\end{aligned}
\end{equation}
and the critical and dense conclusions also hold on the infinite grid $\{j\Delta_M:j\ge 1\}$ ($U=\infty$).
\end{theorem}

\begin{proof}
\emph{Non-asymptotic continuous upper bound.} Under $P_\nu$, $W_u=Y_u-\nu u$ is standard Brownian motion and It\^o's formula on $L_u=\log B_u=\frac{m}{b(u)}(Y_u-uX)-\frac{M}{2}w(u)$ cancels the quadratic variation against $-\frac{M}{2b(u)^2}\dd u$, yielding
\[
\dd B_u = \frac{mB_u}{b(u)}\dd W_u - \frac{mB_u}{b(u)^2}(S_u-\nu b(u))\dd u.
\]
Since $\log B_u\sim N(-\frac{M}{2}w(u),Mw(u))$ under $P_\nu$, the stochastic integrand $H_u=mB_u/b(u)$ satisfies the global $L^2$ identity
\[
\int_0^\infty \E_{P_\nu}[H_u^2]\dd u = \int_0^\infty M b(u)^{-2}e^{M w(u)}\dd u = e^M - 1 < \infty.
\]
Hence the stochastic integral $A_t=\int_0^t H_u\dd W_u$ is an $L^2$-bounded martingale with $\E_{P_\nu}[A_\tau]=0$ at every almost surely finite stopping time $\tau$ (passing from bounded stopping times via $\tau\wedge l$ and uniform integrability). For the drift density $D_u=-mB_u(S_u-\nu b(u))/b(u)^2$, tilting via \eqref{eq:gaussian-numeraire} gives $S_u-\nu b(u)\sim N(0,b(u))$ under $B_u\dd P_\nu$, so $\E_{P_\nu}[(D_u)_+]=m\phi(0)b(u)^{-3/2}$ and $\int_0^\infty \E_{P_\nu}[|D_u|]\dd u<\infty$. Therefore
\[
\E_{P_\nu}[B_\tau]\le 1+\int_0^U \E_{P_\nu}[(D_u)_+]\dd u = 1+m C_0^G(U)
\]
for every $\nu\in\R$ (and by Fatou on $\tau\wedge l$, also when $\tau=\infty$ is permitted using $B_\infty=\lim_{u\to\infty}B_u$, since $W_u/u\to 0$ almost surely by Borel--Cantelli on $\sup_{s\le l+1}|W_s|$). Dividing $B_u$ by $1+mC_0^G(U)$ gives a valid e-process proving \eqref{eq:gaussian-nonasymp}.

\emph{Grid upper bound.} Telescoping $B_\tau$ on $\Tcal_M$ and applying Proposition~\ref{prop:two-look-tv} to each consecutive pair yields $\E_{P_\nu}[B_\tau]\le L_M\le K$, where $L_M:=1+\sum_{j=1}^{K-1}G(m\Delta_M/(\sqrt{b_j}b_{j+1}))$, proving $R^G(M,\Tcal_M)\le \log L_M$. When $m\Delta_M\to d\in(0,\infty)$, Lipschitz Riemann approximation yields $L_M/m\to C_d^G(U)$ (and on $\{j\Delta_M:j\ge 1\}$, each summand is dominated by $m\phi(0)\int_{u_j}^{u_{j+1}}v_G(u)\dd u$, yielding $L_M^\infty/m\to C_d^G(\infty)$).

\emph{Sharp grid lower bound (critical and sparse).} Fix $0<\rho<1$, $m>1$, and $U<\infty$. Put $\eta_j=\frac{1}{2}(1-\rho)m\Delta/(b_j(b_j+\Delta))$, $\Wcal_j=[Z_j-\eta_j,Z_j+\eta_j]$, $F_j=G(2\sqrt{b_j}\,\eta_j)$, $W_M=\sum_{j=1}^K F_j$, $p_j=F_j/W_M$, and the expanding prior interval $J=[-m^2,m^2]$ (an expanding interval ensures that the omitted boundary margin has vanishing probability $1/m$). Define $\Qsf$ by drawing $j\sim p_j$, $\nu_0\sim\Unif(J)$, and path from $Q_{\nu_0-mw(u_j)}$, and $\Vsf_0$ from the first-entry stopping time $\tau_\nu=\inf\{j:\nu\in\Wcal_j\}\wedge K$ integrated over $\nu\sim\Unif(J)$. Setting $\Vsf=(1-m^{-1})\Vsf_0+m^{-1}\Qsf$ (mixing with $m^{-1}\Qsf$ guarantees $D=\dd\Vsf/\dd\Qsf \ge m^{-1}$ everywhere so that $\log^- D$ is controlled), we obtain $R^G(M,\Tcal_M)\ge \int\log D\dd\Qsf$ and
\[
  D \ge m^{-1} + \frac{1-m^{-1}}{p_j}\frac{\int_{(J\cap\Wcal_j)\setminus\bigcup_{i<j}\Wcal_i} k_j(\nu)\dd\nu}{\int_J k_j(\nu)\dd\nu},
  \qquad k_j(\nu)=\exp\!\bigl(-\tfrac{1}{2}b_j(\nu-Z_j)^2\bigr).
\]
On the good event where $\Wcal_j\subset J$ and $\Wcal_j\cap\Wcal_i=\varnothing$ for all $i<j$, enlarging the denominator to $\R$ gives $D\ge (1-m^{-1})W_M$. Under any $Q_\theta$, joint normality and zero covariance of $Z_i-Z_j$ with $Z_j$ yield the exact Gaussian bridge kernel $Z_i\mid Z_j \sim N(Z_j-mt_{ij},t_{ij})$ with $t_{ij}=w(u_j)-w(u_i)=b_i^{-1}-b_j^{-1}$. Since forward increments of $w$ decrease, $\eta_i+\eta_j\le (1-\rho)mt_{ij}$, so $\Prob(\Wcal_i\cap\Wcal_j\neq\varnothing\mid Z_j)\le \exp(-\rho^2 m^2 t_{ij}/2)$. Since $\eta_j\le m/2$, $\nu_0$ lies within $m$ of $\partial J$ with probability $1/m$, and otherwise $|Z_j-\nu_0|\le m/2$ (failing with probability $\le 2e^{-m^2/8}$) guarantees $\Wcal_j\subset J$. Summing the geometric series over $i<j$ with $t_{ij}\ge (j-i)\Delta/(1+U)^2$ bounds the total failure probability by
\[
  e_M = m^{-1} + 2e^{-m^2/8} + \frac{e^{-cm^2\Delta}}{1-e^{-cm^2\Delta}},
  \qquad c = \frac{\rho^2}{2(1+U)^2}.
\]
In both critical ($m\Delta\to d>0$) and sparse ($K/m\to 0$, hence $m\Delta\to\infty$) regimes, $m\Delta$ is bounded away from $0$, so $m^2\Delta = \Omega(m)$ and $e_M\log m \to 0$. Moreover $2\sqrt{b_j}\,\eta_j \ge (1-\rho)m\Delta/[\sqrt{1+U}(1+2U)]$ is bounded away from $0$, so $|\log((1-m^{-1})W_M)| = O(1+\log m)$ and
\[
  R^G(M,\Tcal_M) \ge \log((1-m^{-1})W_M) - e_M\bigl(|\log((1-m^{-1})W_M)| + \log m\bigr) = \log W_M + o(1).
\]
Letting $\rho\downarrow 0$ yields the critical lower bound $\tfrac{1}{2}\log M+\log C_d^G(U)+o(1)$ and the sparse lower bound $\log K_M+o(1)$. Restricting continuous, dense, and infinite schedules to critical subgrids and letting $d\downarrow 0$ (and $T\uparrow\infty$ when $U=\infty$) completes all cases.
\end{proof}

\begin{corollary}[Discrete i.i.d.\ Gaussian samples under full filtrations]\label{cor:gaussian-iid}
Observe $n$ i.i.d.\ baseline draws $X_1,\dots,X_n\sim N(\vartheta,1)$ followed by independent $Y_1,\dots,Y_{\lfloor nU\rfloor}\sim N(\vartheta+\delta_n,1)$ with known $\delta_n\neq 0$, monitored at batch ends of size $l_n\ge 1$. Under the full sample filtration, the minimax regret equals $R^G(n\delta_n^2,\Tcal)$ on the grid of spacing $\Delta=l_n/n$. In particular, for one-by-one monitoring ($l_n=1$) with fixed $\delta\neq 0$,
\[
R_n^G = \tfrac{1}{2}\log n + \log|\delta| + \log\!\left[\sqrt{\frac{2}{\pi}}\Bigl(1-\frac{1}{\sqrt{1+U}}\Bigr)\right] + o(1).
\]
\end{corollary}

\begin{proof}
Put $s=\sgn(\delta_n)$, $X = s n^{-1/2}\sum_{i=1}^n X_i$, and $Y_{k/n} = s n^{-1/2}\sum_{i=1}^k Y_i$. The baseline $X$ and block increments match the grid laws of Theorem~\ref{thm:gaussian-master} with $\theta=s\sqrt{n}\,\vartheta$ and $M=n\delta_n^2$, and the number of complete batches is $\lfloor\lfloor nU\rfloor/l_n\rfloor = \lfloor U/\Delta\rfloor$. To prove exact equality under the full observation filtrations, subtract from each observation in a sample batch its batch sample mean, and on each Brownian grid interval of length $\Delta$ subtract from each increment at elapsed time $t$ the fraction $t/\Delta$ of the endpoint increment. By joint normality and zero covariance, both the sample residuals (including baseline residuals) and Brownian-bridge residuals have parameter-free laws independent of the block sums across all batches, and together with the block sums they measurably reconstruct the full observations while leaving the prefix num\'eraires $B_u$ unchanged.

Hence any sum-filtration valid process remains valid in either full filtration (fixing the residual sequence yields a valid sum-filtration stopping rule, and integrating over residuals preserves $\E_P[E_\tau]\le 1$ by Fubini). Conversely, given any valid process $E$ in a full filtration, integrating $E_{u_k}$ over the parameter-free residual sequence up to look $u_k$ defines a common adapted process $\widetilde E$ on the sum filtration (setting exceptional infinite values to $0$ on a common null set). Integrating over residuals preserves $\E_P[\widetilde E_\tau]\le 1$ for every sum-filtration stopping time, and conditional Jensen's inequality on $-\log(E/B)$ guarantees $L_{u_k}(Q_\theta,\widetilde E)\le L_{u_k}(Q_\theta,E)$ because $B_{u_k}$ depends only on the block sums. Thus the minimax regrets are identical, and $d_M=|\delta|/\sqrt{n}\to 0$ yields the one-by-one formula from \eqref{eq:gaussian-grid}.
\end{proof}

\subsection{General One-Dimensional Natural Exponential Families}

Fix $0<U<\infty$. Let $\{P_t:t\in\Theta\}$ be a one-dimensional natural exponential family (NEF) on a common $\sigma$-finite carrier $\mu$ \citep{barndorff1978information}:
\begin{equation}\label{eq:nef-def}
p_t(z)=\exp\{tT(z)-A(t)\},\qquad A(t)=\log\int e^{tT(z)}\dd\mu(z),\qquad t\in\Theta,
\end{equation}
where $T$ is nonconstant modulo $\mu$ and $\Theta\subset\R$ is an open interval on which $A<\infty$. \emph{No steepness, boundedness of $T$, or sample-MLE existence is assumed.} Write $\xi(t)=A'(t)=\E_{P_t}[T]$ and $V(t)=A''(t)=\Var_{P_t}(T)>0$. Fix a nondegenerate compact interval $\Theta_0=[a_0,b_0]\subset\Theta$ and a known $C^1$ shift map $g$ on a neighborhood of $\Theta_0$ with $g(\Theta_0)\subset\Theta$ and $g(\theta)\neq\theta$ for all $\theta\in\Theta_0$.

With $N=\lfloor nU\rfloor\ge 1$, $\Tcal_n=\{1,\dots,N\}$, and $\F_k=\sigma(X_1,\dots,X_n,Y_1,\dots,Y_k)$, let $P_\lambda^{(k)}=P_\lambda^{\otimes(n+k)}$ ($\lambda\in\Theta$) and $Q_\theta^{(k)}=P_\theta^{\otimes n}\otimes P_{g(\theta)}^{\otimes k}$ ($\theta\in\Theta_0$). At each $(k,\theta)$, all prefix laws are mutually equivalent and $\log(\dd Q_\theta^{(k)}/\dd P_\lambda^{(k)})$ is $Q_\theta^{(k)}$-integrable, so the conditions of \citet{larsson2025numeraire} hold and the fixed-look num\'eraire $E^*_{k,\theta}$ maximizing $\E_{Q_\theta^{(k)}}[\log D]$ over all fixed-look e-variables $D\in\Dcal_k$ exists and is unique up to null sets. Define
\begin{equation}\label{eq:nef-regret}
R_n(\Theta_0,\Tcal_n) = \inf_{E\text{ valid}}\ \sup_{\theta\in\Theta_0,\;k\in\Tcal_n}
\E_{Q_\theta^{(k)}}\!\left[\log\frac{E^*_{k,\theta}}{E_k}\right],
\end{equation}
and let $m_u(\theta)\in\Theta$ be the unique point-null KL minimizer satisfying $\xi(m_u(\theta))=(\xi(\theta)+u\xi(g(\theta)))/(1+u)$, with point-null KL divergence $K_{k,\theta}:=\KL(Q_\theta^{(k)}\Vert P_{m_{k/n}(\theta)}^{(k)})$.

\begin{theorem}[Half-logarithmic rate for general 1D natural exponential families]\label{thm:nef-rate}
Under the hypotheses above, there exists a finite constant $C$ independent of $n,k,\theta$ such that
\begin{equation}\label{eq:nef-discrepancy}
0 \le K_{k,\theta} - \E_{Q_\theta^{(k)}}[\log E^*_{k,\theta}] \le C,
\end{equation}
and for the full monitoring schedule $\Tcal_n=\{1,\dots,\lfloor nU\rfloor\}$,
\begin{equation}\label{eq:nef-halflog}
R_n(\Theta_0,\Tcal_n) = \tfrac{1}{2}\log n + O(1)\qquad (n\to\infty).
\end{equation}
The upper rate is achieved by the universal inference e-process \citep{wasserman2020universal}
\begin{equation}\label{eq:ui-process}
E_k^{\mathrm{UI}} = \frac{\bar q^{(k)}}{\sup_{\lambda\in\Theta}p_\lambda^{(k)}},
\qquad \bar q^{(k)}=\int_{\Theta_0}q_t^{(k)}\,\pi(\dd t),\quad \pi=\Unif(\Theta_0).
\end{equation}
\end{theorem}

\begin{proof}
\emph{Step 1: Global $O(1)$ bound on maximized null log-likelihood.} Fix $(k,\theta)$ and put $N_k=n+k$, $m=m_{k/n}(\theta)$, $P=P_m^{(k)}$, $Q=Q_\theta^{(k)}$, $S=\sum_{i=1}^n T(X_i)+\sum_{i=1}^k T(Y_i)$, $Z=S-N_k\xi(m)$, $\Lambda=\log(\dd Q/\dd P)$, and
\[
W = \log\frac{\sup_{\lambda\in\Theta}p_\lambda^{(k)}}{p_m^{(k)}}
= \sup_{h:m+h\in\Theta}\{hZ - N_k[A(m+h)-A(m)-h\xi(m)]\}.
\]
For any $x>0$, each event $\{hZ-N_k[A(m+h)-A(m)-h\xi(m)]>x\}$ with $h>0$ is an upper half-line in $Z$ of $P$-probability at most $e^{-x}$ by Markov's inequality on the likelihood ratio. Because upper half-lines are nested, their countable union over a dense subset of $\{h>0\}$ has the same bound $e^{-x}$; combining with $\{h<0\}$ yields $P(W>x)\le 2e^{-x}$ (including when the supremum is approached at an excluded boundary of $\Theta$).

Let $I$ be the closed interval spanned by $\Theta_0\cup g(\Theta_0)$, choose $\delta>0$ with $I_\delta=[\min I-\delta,\max I+\delta]\subset\Theta$, and put $c=\min_{I_\delta}V>0$, $v_+=\max_I V$. By definition of $m$, $\E_Q[Z]=0$ and $\E_Q[Z^2]\le N_k v_+$. On $\mathcal{A}=\{|Z|\le N_k c\delta/4\}$, concavity in $h$ forces the supremum inside $[-\delta,\delta]$, giving $W\le Z^2/(2N_k c)$, while Chebyshev's inequality gives $Q(\mathcal{A}^c)\le 16v_+/(N_k c^2\delta^2)$. To control $\Lambda^+$ on $\mathcal{A}^c$ uniformly in $N_k$, write the exact centered decomposition
\[
  \Lambda - K_{k,\theta}
  \;=\; (\theta - m)\sum_{i=1}^n\bigl(T(X_i)-\xi(\theta)\bigr)
       + \bigl(g(\theta)-m\bigr)\sum_{i=1}^k\bigl(T(Y_i)-\xi(g(\theta))\bigr),
\]
where both coefficients have magnitude at most $|I|$, so $0\le K_{k,\theta} = \E_Q[\Lambda] \le \tfrac{1}{2}N_k v_+|I|^2$ and $\Var_Q(\Lambda) \le N_k v_+ |I|^2$. Since $\Lambda^+ \le K_{k,\theta} + |\Lambda - K_{k,\theta}|$, applying Cauchy--Schwarz to the centered term yields
\[
  \E_Q[\ind_{\mathcal{A}^c}\Lambda^+]
  \;\le\; K_{k,\theta}\,Q(\mathcal{A}^c) + \sqrt{\Var_Q(\Lambda)\,Q(\mathcal{A}^c)}
  \;\le\; \frac{8 v_+^2 |I|^2}{c^2\delta^2} + \frac{4 v_+ |I|}{c\delta} \;=:\; C_1,
\]
independently of $n,k,\theta$. Splitting $\mathcal{A}^c$ into $\{W\le 2\Lambda\}$ and $\{W>2\Lambda\}$, and on the latter changing measure to $P$ via $e^{\Lambda} < e^{W/2}$, yields
\[
\E_Q[W\ind_{\{W>2\Lambda\}}] \le \E_P[We^{W/2}] \le 2\int_0^\infty (1+x/2)e^{-x/2}\dd x = 8,
\]
and hence $\E_Q[W]\le v_+/(2c)+2C_1+8=:C$ uniformly in $n,k,\theta$.

\emph{Step 2: Benchmark equivalence and upper rate.} For any consistent family $f^{(k)}$ ($q_\theta^{(k)}$ or $\bar q^{(k)}$), $D_k(f)=f^{(k)}/\sup_{\lambda\in\Theta}p_\lambda^{(k)}$ is a valid e-process because $\E_{P_\lambda}[D_\tau(f)]\le \sum_{k=1}^N \int_{\{\tau=k\}}f^{(N)}\dd\mu^{\otimes(n+N)}=1$. Testing $D_k(q_\theta)$ as a fixed-look competitor yields $K_{k,\theta}-C\le \E_Q[\Lambda-W]\le \E_Q[\log E^*_{k,\theta}]\le K_{k,\theta}$, proving \eqref{eq:nef-discrepancy}. For $E_k^{\mathrm{UI}}$, restricting the prior $\pi$ to $J=\Theta_0\cap[\theta-r_n,\theta+r_n]$ with $r_n=\min(|\Theta_0|,n^{-1/2})$ gives $\E_Q[\log(q_\theta^{(k)}/\bar q^{(k)})]\le \log(|\Theta_0|/r_n)+\tfrac{1}{2}v_+(n+k\|g'\|_\infty^2)r_n^2\le \tfrac{1}{2}\log n+C_2$. Therefore $\E_Q[\log(E^*_{k,\theta}/E_k^{\mathrm{UI}})]\le \E_Q[W]+\E_Q[\log(q_\theta^{(k)}/\bar q^{(k)})]\le \tfrac{1}{2}\log n+C+C_2$.

\emph{Step 3: Matching $\tfrac{1}{2}\log n - O(1)$ lower rate.} Pick $\lambda_*\in(a_0,b_0)$ and set $F(t,u)=\xi(t)-\xi(\lambda_*)+u(\xi(g(t))-\xi(\lambda_*))$. Since $\partial_t F=V(t)>0$ and $\xi(g(\lambda_*))\neq\xi(\lambda_*)$, the implicit function theorem yields $u_*\in(0,U]$ and a unique curve $t(u)\in\Theta_0$ on $[0,u_*]$ with $m_u(t(u))=\lambda_*$ and $|\xi(t(v))-\xi(t(u))|\ge b_1|u-v|$ for some $b_1>0$. Set $l_n=\lceil\sqrt{n}\rceil$, $J=\lfloor nu_*/l_n\rfloor\sim u_*\sqrt{n}$, $k_j=jl_n$, and $\theta_j=t(k_j/n)$. Applying the alignment inequality of Theorem~\ref{thm:alignment-fixedK}(i) at $P_{\lambda_*}$ with $Z=\mathbf{X}=(X_1,\dots,X_n)$ and replacing the point likelihood ratios $L_j$ by the true benchmarks $E^*_{k_j,\theta_j}$ at cost at most $C$ via \eqref{eq:nef-discrepancy} gives
\[
R_n(\Theta_0,\Tcal_n) \ge \log J - H(J_0\mid\mathbf{X}) - C.
\]
Letting $\widehat J$ minimize $|\bar T_X-\xi(\theta_j)|$, we have $\E|\widehat J-J_0|\le 2\sqrt{v_+}/b_1=O(1)$. Comparing $J_0-\widehat J$ against $w_l=2^{-|l|}/3$ on $\Z$ bounds $H(J_0\mid\mathbf{X})\le \log 3 + (\log 2)\cdot 2\sqrt{v_+}/b_1=O(1)$, completing \eqref{eq:nef-halflog}.
\end{proof}

\begin{remark}[Relation to \citet{hao2026general}, \citet{grunwald2026simple}, and companion exact RIPr results]\label{rem:hao-grunwald}
Theorem~\ref{thm:nef-rate} gives a rate-level $\tfrac{1}{2}\log n+O(1)$ guarantee (without identifying the exact leading constant, in contrast to Theorems~\ref{thm:poisson-cont} and~\ref{thm:gaussian-master}). Our universal-inference upper bound aligns closely with \citet{hao2026general}, who show that for composite exponential-family nulls of dimension $d$, universal inference incurs a $(d/2)\log n + O(1)$ e-power gap relative to the conditional e-variable $S_{\mathrm{COND}}$, while in strictly anti-simple regular families $S_{\mathrm{GRO}}$ and $S_{\mathrm{COND}}$ agree up to $o(1)$. Moreover, for simple families (Poisson, Gaussian location, Bernoulli), \citet{grunwald2026simple} show that the discrepancy \eqref{eq:nef-discrepancy} is identically $0$. In our companion paper \citep{companion2026condgro}, we characterize exactly when $S_{\mathrm{COND}} \equiv S_{\mathrm{GRO}}$ in $k$-sample exponential families, derive the exact continuous Dirichlet-mixture RIPr for Gamma and Negative Binomial families (yielding exact uniform discrepancy bounds of order $O(1)$ and disproving the two-component conjecture of \citealp{hao2024evalues}), and construct an Inverse Gaussian counterexample separating strict anti-simplicity from conditional optimality.
\end{remark}

\subsection{Breaking \texorpdfstring{$O(1)$}{O(1)} Benchmark Equivalence via a Global KL Near-Tie}

Theorem~\ref{thm:nef-rate}'s uniform $O(1)$ bound \eqref{eq:nef-discrepancy} relies critically on the global convexity of the log-likelihood in natural exponential families (used in Step~1 to rule out distant high-likelihood modes via nested half-lines). The following example demonstrates that local smoothness, positive Fisher information, and a globally unique, strictly moving point-null KL projection do \emph{not} suffice once a distant component of a disconnected parameter space creates a global KL near-tie.

\begin{proposition}[Disconnected smooth model with a global KL near-tie and $\Omega(\sqrt{n})$ discrepancy]\label{prop:curved-counterexample}
Consider unit-covariance bivariate normal observations $N(z(t),I_2)$ parameterized on the disconnected open set $(-1,1)\cup(2,3)$ by
\[
z(t) = \begin{cases}
(t, t^2), & -1<t<1,\\
(0, \tfrac{1}{2}+t-2), & 2<t<3,
\end{cases}
\]
with $\Theta_0=[-\tfrac{1}{2},-\tfrac{1}{4}]$, $g(\theta)=-\theta$, and $U=1$. Then the model is smooth and identifiable with Fisher information $\|z'(t)\|^2\ge 1$ everywhere, and the point-null KL projection $m_u(\theta)$ is globally unique and strictly increasing in $u$. Nevertheless, at $\theta=-\tfrac{1}{2}$ and $k=n$, the benchmark discrepancy diverges at rate $\Omega(\sqrt{n})$:
\[
K_{n,-1/2} - \E_{Q_{-1/2}^{(n)}}[\log E^*_{n,-1/2}]
\ge \E_Q\!\left[\log\frac{1+e^{D_n}}{2}\right]
\ge h_n\sqrt{\frac{n}{\pi}} - h_n - \log 2,
\qquad h_n = \frac{1}{2}+\frac{1}{n},
\]
where $D_n\sim N(-h_n,2nh_n^2)$.
\end{proposition}

\begin{proof}
Because $\KL(N(\mu_1,I_2)\Vert N(\mu_2,I_2))=\tfrac{1}{2}\|\mu_1-\mu_2\|^2$, $m_u(\theta)$ minimizes squared distance to $(x,y)=(\theta\frac{1-u}{1+u},\theta^2)$. On $(-1,1)$, $(t-x)^2+(t^2-y)^2$ has second derivative $2+12t^2-4y\ge 1$ (since $y\le 1/4$), giving a unique minimizer between $\theta$ and $0$ with positive $u$-derivative $-2\theta/[(1+u)^2(1+6t^2-2y)]>0$, while every point on the second branch $(2,3)$ lies strictly farther from $(x,y)$ than $(0,0)$. At $\theta=-\tfrac{1}{2}$ and $k=n$, $m_1(-\tfrac{1}{2})=0$, yet the excluded boundary endpoint $t=2$ of the second branch lies at the exact same squared distance ($1/16$) from $(0,1/4)$ as $t=0$ (an exact tie in the closure of the parameter space), so the interior point $t=2+1/n$ has squared distance $h_n^2 - 2\cdot\frac{1}{4} h_n + \frac{1}{16} = \frac{1}{16} + \frac{1}{2n} + \frac{1}{n^2}$, nearly tying $t=0$. Comparing $P_0^{(n)}$ with $P_{2+1/n}^{(n)}$, their log-likelihood ratio $D_n=\log(\dd P_{2+1/n}^{(n)}/\dd P_0^{(n)})$ has law $N(-h_n,2nh_n^2)$ under $Q$. Since every $D\in\Dcal_n$ is valid under the equal mixture $\tfrac{1}{2}(P_0^{(n)}+P_{2+1/n}^{(n)})$, Jensen's inequality gives $K_{n,-1/2}-\E_Q[\log E^*_{n,-1/2}]\ge \E_Q[\log((1+e^{D_n})/2)]\ge \E_Q[(D_n)_+]-\log 2\ge h_n\sqrt{n/\pi}-h_n-\log 2$.
\end{proof}

Figure~\ref{fig:gaussian-curved} illustrates both the exact non-asymptotic Gaussian upper bound \eqref{eq:gaussian-nonasymp} converging cleanly to $\log C_0^G(U)$ and the contrast between the uniform $O(1)$ benchmark discrepancy in 1D NEFs (including the Gamma uniform bound from \citealp{companion2026condgro}) and the $\Omega(\sqrt{n})$ near-tie divergence of Proposition~\ref{prop:curved-counterexample}.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_gaussian_and_curved.pdf}
\caption{Gaussian shift bounds and the 1D NEF vs.\ global near-tie boundary. (a)~Centered non-asymptotic Gaussian upper bound $\log(M^{-1/2}+C_0^G(U))$ for $U=1$ and $U=\infty$ approaching the sharp continuous and critical-grid limits $\log C_d^G(U)$. (b)~Point-vs.-composite benchmark discrepancy: zero for Poisson/Gaussian/Bernoulli, uniformly bounded by $1/8$ for $\Exp(1)\otimes\Exp(2)$ \citep{companion2026condgro}, versus $\Omega(\sqrt{n})$ growth in the disconnected smooth model of Proposition~\ref{prop:curved-counterexample}.}
\label{fig:gaussian-curved}
\end{figure}

\section{Pharmacovigilance Simulation Study: E-Processes versus CMaxSPRT}\label{sec:simulations}

To translate the logarithmic anytime-validity price $\tfrac{1}{2}\log M + \log C + o(1)$ into concrete operational metrics---Type~I error, detection power, and expected stopping time---we conduct a Monte Carlo study modeled on post-marketing vaccine and drug safety surveillance with a finite historical baseline \citep{li2010conditional,kulldorff2011maximized}.

\subsection{Experimental Design and Competitors}

We monitor prospective Poisson event counts over normalized horizon $U=1$ (equal prospective and historical exposures) on an equally spaced schedule of $K=25$ looks ($u_j = j/25$, $j=1,\dots,25$) at nominal significance level $\alpha = 0.05$, under the alternative rate ratio $r = 1.6$ across historical baseline scales $M \in \{25, 50, 100, 200, 400\}$ ($8{,}000$ independent replicates per $M$ under both the null $P_M$ and the alternative $Q_{M,r}$). We compare five procedures:
\begin{enumerate}[label=(\arabic*),leftmargin=1.8em,nosep]
  \item \textbf{Oracle fixed-look num\'eraire $B_u$ (invalid sequentially):} rejects at the first look with $B_u \ge 1/\alpha = 20$. Because $(B_u)$ is not an e-process, it serves as the unattainable fixed-look benchmark against which minimax regret is defined.
  \item \textbf{Gated Snell e-process $E^{\mathrm{Snell}}_u$:} the cap-$M$ gated process $E_u = (1 + \ind_{A_M} B_u)/(1 + L_M(\Tcal))$ from Section~\ref{sec:poisson} ($\epsilon=0.35$) with grid-maximized upper bound $L_M(\Tcal) = 1 + \sum_{j=1}^{K-1} D_j$ evaluated over a dense $480$-point $\lambda$-grid spanning $[0.05, 20M]$ without Monte Carlo simulation, rejecting when $E_u \ge 1/\alpha$.
  \item \textbf{$M$-free universal inference e-process $E^{\mathrm{UI}}_u$:} the cap-free universal inference e-process \citep{wasserman2020universal} using a single fixed diffuse prior $\mathrm{Gamma}(\text{shape }0.5, \text{rate }0.005)$ (mean $100$, completely independent of $M$) and exact Poisson profile MLE denominator $\sup_{\lambda>0} p_\lambda^{(u)}$, rejecting when $E^{\mathrm{UI}}_u \ge 1/\alpha$. Unlike the grid-calibrated procedures, $E^{\mathrm{UI}}_u$ is valid simultaneously across all $\lambda>0$ and all stopping times, including unplanned interim looks.
  \item \textbf{Uniform mixture e-process $B_u/K$:} the baseline-free Bonferroni-style e-process calibrated to the $K=25$ grid with constant regret $\log K = \log 25 \approx 3.219$, rejecting when $B_u/K \ge 1/\alpha$.
  \item \textbf{Oracle-calibrated CMaxSPRT \citep{li2010conditional}:} uses the exact conditional binomial log-likelihood ratio $\log\sup_{\tilde r\ge 1} \mathrm{LR}_u(\tilde r)$ given $S_u = X + N_u$, with critical value $\mathrm{cv}_{\mathrm{CMaxSPRT}}$ calibrated via Monte Carlo at the true null rate $\lambda = M$ to exact Type~I error $\alpha = 0.05$ on the $K=25$ grid. (Because \citealp{li2010conditional} calibrate conditionally on the observed historical count $X$ without knowing $\lambda$, oracle calibration at $\lambda=M$ gives CMaxSPRT a slightly favorable benchmark.)
\end{enumerate}

\subsection{Results and Operational Trade-Offs}

Table~\ref{tab:sim-cmaxsprt} and Figure~\ref{fig:cmaxsprt} report empirical Type~I error, power, mean normalized stopping time $\E[\tau]$ (capped at $U=1$ when no rejection occurs), and empirical worst-look log regret relative to $B_u$.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\caption{Pharmacovigilance Monte Carlo comparison ($8{,}000$ replicates per $M$, $U=1$, $K=25$ looks, $r=1.6$, $\alpha=0.05$). Reproduced by \texttt{paper/scripts/run\_\allowbreak paperB\_\allowbreak power\_\allowbreak simulations.py} (saved in \texttt{paper/data/paperB\_\allowbreak simulations.json} with script SHA-256).}
\label{tab:sim-cmaxsprt}
\begin{tabular}{@{}rcccccccccc@{}}
\toprule
& \multicolumn{2}{c}{Oracle $B_u$} & \multicolumn{3}{c}{Gated $E^{\mathrm{Snell}}$} & \multicolumn{3}{c}{$M$-free $E^{\mathrm{UI}}$} & \multicolumn{2}{c}{Oracle CMaxSPRT} \\
\cmidrule(lr){2-3}\cmidrule(lr){4-6}\cmidrule(lr){7-9}\cmidrule(lr){10-11}
$M$ & Power & $\E[\tau]$ & Power & $\E[\tau]$ & Regret & Power & $\E[\tau]$ & Regret & Power & $\E[\tau]$ \\
\midrule
25  & 0.330 & 0.848 & 0.153 & 0.944 & 0.650 & 0.018 & 0.995 & 2.907 & 0.477 & 0.701 \\
50  & 0.681 & 0.604 & 0.495 & 0.758 & 0.890 & 0.212 & 0.918 & 3.031 & 0.748 & 0.508 \\
100 & 0.919 & 0.346 & 0.841 & 0.474 & 1.143 & 0.654 & 0.665 & 3.281 & 0.954 & 0.295 \\
200 & 0.991 & 0.178 & 0.980 & 0.248 & 1.357 & 0.942 & 0.370 & 3.780 & 0.999 & 0.148 \\
400 & 1.000 & 0.093 & 1.000 & 0.124 & 1.546 & 0.998 & 0.191 & 4.779 & 1.000 & 0.081 \\
\bottomrule
\end{tabular}
\par\vspace{3pt}\parbox{0.92\textwidth}{\scriptsize \emph{Note:} Null Type~I error across $M$: Oracle $B_u$: $0.010$--$0.030$ (violates $\E[B_\tau]\le 1$); $E^{\mathrm{Snell}}$: $0.0006$--$0.008$; $M$-free $E^{\mathrm{UI}}$ (fixed $\Gamma(0.5, 0.005)$ prior): $\le 0.001$; uniform $B_u/K$: $\le 0.001$ (power $0.010, 0.184, 0.654, 0.954, 0.999$, regret $\log 25 = 3.219$); Oracle CMaxSPRT: calibrated to $0.050$ at $\lambda=M$.}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig5_power_and_cmaxsprt.pdf}
\caption{Pharmacovigilance simulation ($U=1$, $K=25$, $r=1.6$, $\alpha=0.05$, $8{,}000$ replicates). (a)~Sequential detection power at $\alpha=0.05$ versus historical baseline mean $M$: the gated Snell e-process $E^{\mathrm{Snell}}$ substantially outperforms both uniform mixing ($B_u/K$) and genuinely $M$-free universal inference ($E^{\mathrm{UI}}$ with fixed $\Gamma(0.5,0.005)$ prior), approaching oracle $B_u$ power by $M\ge 100$ while trailing oracle-calibrated CMaxSPRT due to Ville's conservative threshold. (b)~Empirical worst-look expected log regret relative to the fixed-look num\'eraire $B_u$: $E^{\mathrm{Snell}}$ tracks the theoretical $\tfrac{1}{2}\log M$ scaling well below $E^{\mathrm{UI}}$, $B_u/K$ ($\log 25\approx 3.219$), and the continuous-time bound $\log(1+\sqrt{M}\,C(1,1.6))$. Mean normalized stopping times $\E[\tau]$ are reported in Table~\ref{tab:sim-cmaxsprt}.}
\label{fig:cmaxsprt}
\end{figure}

Three operational lessons emerge directly from Table~\ref{tab:sim-cmaxsprt} and Figure~\ref{fig:cmaxsprt}:
\begin{enumerate}[label=(\roman*),leftmargin=1.8em,itemsep=2pt]
  \item \emph{Gated Snell e-process versus naive $B_u/K$ and genuinely $M$-free $E^{\mathrm{UI}}$.} Because the Snell normalizer $L_M(\Tcal)$ grows only as $\sqrt{M}\,C_d(U,r)$ rather than linearly in $K$, $E^{\mathrm{Snell}}$ slashes worst-look log regret by $1.7$--$2.6$ nats relative to $B_u/K$ ($\log 25 = 3.219$) and by $2.1$--$3.2$ nats relative to genuinely $M$-free $E^{\mathrm{UI}}$ (which must pay both the null profile-MLE penalty and the fixed prior mismatch as $M$ varies over an order of magnitude). At $M=100$, this lifts power from $65.4\%$ ($B_u/K$ and $E^{\mathrm{UI}}$) to $84.1\%$ ($E^{\mathrm{Snell}}$) while cutting mean stopping time from $0.68$ and $0.67$ down to $0.47$.
  \item \emph{Translating the $\tfrac{1}{2}\log M$ price into stopping delay.} Relative to the unattainable oracle $B_u$, $E^{\mathrm{Snell}}$ pays an empirical log regret growing cleanly along $\tfrac{1}{2}\log M + \text{const}$ (rising by $0.24$, $0.25$, $0.21$, $0.19$ nats per doubling of $M$, closely tracking $\tfrac{1}{2}\log 2 \approx 0.347$ minus the sub-asymptotic finite-$K$ effect). At $M=200$, this translates into a modest $1.1\%$ power gap ($98.0\%$ vs.\ $99.1\%$) and a delay of $0.07$ exposure units ($0.248$ vs.\ $0.178$).
  \item \emph{Comparison with oracle-calibrated CMaxSPRT and schedule flexibility.} Oracle-calibrated CMaxSPRT achieves higher power ($95.4\%$ vs.\ $84.1\%$ at $M=100$) and shorter stopping time ($0.295$ vs.\ $0.474$) because its Monte Carlo critical value spends the full nominal Type~I error budget ($0.050$), whereas Markov/Ville's inequality on e-processes is inherently conservative (actual Type~I error $0.0006$--$0.008$ for $E^{\mathrm{Snell}}$). In exchange, e-processes require \emph{no} Monte Carlo critical-value calibration and retain exact validity under optional continuation and post-hoc evidence combination across studies \citep{ramdas2023game,grunwald2024safe}. Moreover, $E^{\mathrm{UI}}$ (and a continuous-time-normalized gated process using $L_M((0,U])$ rather than the $K=25$ grid bound $L_M(\Tcal)$) retains exact validity even under arbitrary \emph{unplanned interim looks}, whereas grid-normalized $E^{\mathrm{Snell}}$ and $B_u/K$ are calibrated to the pre-specified schedule $\Tcal$.
\end{enumerate}

\paragraph{Reproducibility and AI-assistance disclosure.}
All numerical figures, certificates, and simulation tables are reproduced by \texttt{paper/scripts/generate\_\allowbreak figures\_\allowbreak and\_\allowbreak certificates.py} (data and script SHA-256 in \texttt{paper/data/certificates.json}) and \texttt{paper/scripts/run\_\allowbreak paperB\_\allowbreak power\_\allowbreak simulations.py} (data and script SHA-256 in \texttt{paper/data/paperB\_\allowbreak simulations.json}). Proof exploration, simulation scripting, auxiliary Lean~4 formalization, and cross-family verification were carried out with AI assistance (OpenAI Codex, Anthropic Claude, Google Antigravity) under the direction and independent review of the author.

\appendix

\section{Fixed-Null Snell Limits and a Rational Counterexample Certificate}\label{app:snell-rational}

It is instructive to separate the minimax regret $R(M,\Tcal,r)$ from the single-null optimal stopping value $\eta_{\Tcal}(\lambda)=\sup_{\tau\in\Tcal}\E_{P_\lambda}[B_\tau]$, which involves neither the alternative cap $M$ nor the baseline gate $A_M$.

\begin{proposition}[Fixed-null Snell limits]\label{prop:fixed-null-snell}
For fixed $0<U<\infty$ and $r\neq 1$, if $\lambda\to\infty$ and $\sqrt{\lambda}\,\Delta\to d\in(0,\infty)$ on the equally spaced grids of Theorem~\ref{thm:poisson-grid}, then
\begin{equation}\label{eq:fixed-null-limit}
\frac{\eta_{\Tcal}(\lambda)}{\sqrt{\lambda}} \longrightarrow \int_0^U H_d(v(u))\dd u.
\end{equation}
For continuous monitoring on $(0,U]$, the same limit holds with $d=0$.
\end{proposition}

\begin{proof}
Omitting the gate $A_M$ in the telescoping upper bound of Section~\ref{sec:poisson} (setting $M=\lambda$, $x=1$) gives $\limsup \eta_{\Tcal}(\lambda)/\sqrt{\lambda}\le \int_0^U H_d(v(u))\dd u$. For the matching lower bound, apply the causal first-entry stopping rule of Section~\ref{sec:poisson} at the single point $\ell=1$ across all grid looks; by \eqref{eq:poisson-numeraire}, $\E_{P_\lambda}[B_\tau]=\sum_{j=1}^K Q_{\lambda c_j}(\tau=u_j)$, and simultaneous earlier-window exclusion bounds each probability from below by $G((1-\rho)d v_j)-o(1)$. Dividing by $\sqrt{\lambda}$ and letting $\rho\downarrow 0$ yields \eqref{eq:fixed-null-limit}. The continuous case follows from the ungated drift integral and grid restriction.
\end{proof}

\begin{remark}[Failure of a finite-sample Snell sandwich]\label{rem:snell-counterexample}
Although $\eta_{\Tcal}(\lambda)/\sqrt{\lambda}\to \int_0^U H_d(v(u))\dd u$, the naive finite-sample inequality $\int_0^U H_d(v(u))\dd u \le \eta_{\Tcal}(\lambda)/\sqrt{\lambda}$ fails even at exact spacing $\Delta=d/\sqrt{\lambda}$. At $U=1$, $r=2$, $\lambda=256$, and $d=8$ ($\Tcal=\{1/2,1\}$), Proposition~\ref{prop:two-look-tv} gives $\eta_{\{1/2,1\}}(256) = 1 + \TV(\Pois(384),\,\Pois(1024/3))$. Pure rational-arithmetic bracketing (\texttt{fractions.Fraction} in \texttt{paper/scripts/generate\_\allowbreak figures\_\allowbreak and\_\allowbreak certificates.py}, using Taylor alternating-series envelopes for the Poisson CDFs at crossover $362$ and a 512-cell right-endpoint Riemann lower sum for $H_8$) certifies
\[
\frac{\eta_{\{1/2,1\}}(256)}{16} < 0.108602 < 0.10861 < 0.1088 < 0.108969 < \int_0^1 H_8(v(u))\dd u.
\]
\end{remark}

\section{Technical Proofs for Fixed-\texorpdfstring{$K$}{K} Matching Orders}\label{app:fixedK-proofs}

We supply complete proofs of Theorem~\ref{thm:alignment-fixedK}(iii) and Proposition~\ref{prop:known-alt}. Throughout this appendix, $\Tcal=\{u_1,\dots,u_K\}$ ($K\ge 2$) is fixed. For two probability laws $A,D$ on a common space with densities $p,q$, define the overlap $\mathcal{O}(A,D)=\int\min(p,q)=1-\TV(A,D)$ and the pairwise log-loss functional $\mathcal{L}(A,D)=\E_A[\log(1+q/p)]$. Write $D_\beta(M):=M^{-1/2}e^{-\beta M}$.

\begin{lemma}[Pairwise Gaussian and Poisson overlap/loss orders]\label{lem:pair-orders}
\leavevmode
\begin{enumerate}[label=(\roman*),leftmargin=1.8em]
\item For $A=N(\mu_1,\sigma^2)$, $D=N(\mu_2,\sigma^2)$ with standardized separation $\delta=|\mu_1-\mu_2|/\sigma\ge 1$, we have $\mathcal{O}(A,D)=2\Phi(-\delta/2)$, $A(\dd D/\dd A\ge 4)\ge (2\pi)^{-1/2}e^{-(l+l^2)/2}\delta^{-1}e^{-\delta^2/8}$ ($l=\log 4+1$), and $\mathcal{L}(A,D)\le 8(2\pi)^{-1/2}\delta^{-1}e^{-\delta^2/8}$.
\item For $A=\Pois(ta)$, $D=\Pois(tb)$ with fixed $a\neq b>0$ and $t>0$, let $y=(b-a)/\log(b/a)$ and $\mathcal{C}(a,b)=y\log(y/a)-y+a>0$. Then $\mathcal{L}(A,D)\le C_1 t^{-1/2}e^{-t\mathcal{C}(a,b)}$ for large $t$, $A(\dd D/\dd A\ge 4)\ge c_1 t^{-1/2}e^{-t\mathcal{C}(a,b)}$ for large $t$, and $\mathcal{O}(A,D)\ge c_0(1+t)^{-1/2}e^{-t\mathcal{C}(a,b)}$ for \emph{all} $t>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (i) follows by tilting to the midpoint law $H$ under which $L=\log(\dd D/\dd A)\sim N(0,\delta^2)$ and $\dd A = e^{-\delta^2/8 - L/2}\dd H$, integrating $e^{-x/2}\log(1+e^x)$ on $\R$ (bounded by $8$), and integrating over $[\log 4,\log 4+1]$ for the lower tail.

For Part (ii), set $h=\log(b/a)$, $s=\log(y/a)/h\in(0,1)$, and $H=\Pois(ty)$. At count $n$, $L(n)=h(n-ty)$ and $\dd A = e^{-t\mathcal{C}(a,b)-sL}\dd H$. For $v=ty\ge 1$, the modal mass $p_v(n_0)$ ($n_0=\lfloor v\rfloor$) satisfies $3/(20\sqrt{v})\le p_v(n_0)\le e/\sqrt{v}$ (Chebyshev for the lower bound; successive mass ratios $v/(n+1)$ across $\lfloor\sqrt{v}\rfloor$ steps for the upper bound). With $\xi=\min(1-s,s/2)>0$, $e^{-sx}\log(1+e^x)\le (1+2/(es))e^{-\xi|x|}$, and summing the geometric series of spacing $|h|$ bounds $\mathcal{L}(A,D)\le C_1 t^{-1/2}e^{-t\mathcal{C}(a,b)}$. Conversely, setting $J_0=\lceil\log 4/|h|\rceil+2$ and taking $v\ge 2(J_0+1)$, rounding $v+(\log 4)/h$ away from $v$ picks a count within $J_0$ steps of $n_0$ having $\log 4\le L\le \log 4+|h|$; each step retains at least half the previous mass, yielding both $A(L\ge\log 4)\ge c_1 t^{-1/2}e^{-t\mathcal{C}(a,b)}$ and (combining with the $n=0$ mass for small $t$) the global bound $\mathcal{O}(A,D)\ge c_0(1+t)^{-1/2}e^{-t\mathcal{C}(a,b)}$ for all $t>0$.
\end{proof}

\begin{lemma}[Successive selection inequality]\label{lem:succ-select}
Let $A_1,\dots,A_K$ be laws on prefixes up to looks $1,\dots,K$ with positive densities $p_{k,i}$ on $\F_{u_i}$ ($i\le k$). Define $h_i=p_{i,i}/\sum_{j\ge i}p_{j,i}$ and $\alpha_k=h_k\prod_{i<k}(1-h_i)$. Then $(\alpha_k)_{k=1}^K$ is positive, adapted, sums to $1$ pathwise, and obeys
\begin{equation}\label{eq:succ-select-bound}
\E_{A_k}[-\log\alpha_k] \le \sum_{i<k}\mathcal{L}(A_{k,i},A_{i,i}) + \sum_{j>k}\mathcal{L}(A_{k,k},A_{j,k}).
\end{equation}
\end{lemma}

\begin{proof}
Telescoping with $h_K=1$ gives $\sum_k\alpha_k=1$. For $i<k$, $-\log(1-h_i)=\log(1+p_{i,i}/\sum_{j>i}p_{j,i})\le \log(1+p_{i,i}/p_{k,i})$. For $-\log h_k$, $1+\sum_{j>k}p_{j,k}/p_{k,k}\le \prod_{j>k}(1+p_{j,k}/p_{k,k})$. Taking expectations under $A_k$ gives \eqref{eq:succ-select-bound}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:alignment-fixedK}(iii)]
\emph{Upper bound on $\log K - R$.} Apply \eqref{eq:seq-alpha-lb} with the aligned laws $A_k=Q_{\theta_k}$ from Theorem~\ref{thm:alignment-fixedK}(ii) and the adapted weights $\alpha_k$ of Lemma~\ref{lem:succ-select}. On $\F_{u_i}$, the likelihood ratio between $A_i$ and $A_j$ ($i<j$) depends only on $S_i$: $\Pois(Mf_i c_i/c_*)$ vs.\ $\Pois(Mf_i c_j/c_*)$ (Poisson), or normals of variance $b_i$ and standardized separation $\sqrt{Mb_i}\,|w_j-w_i|$ (Gaussian). Lemma~\ref{lem:pair-orders} and \eqref{eq:succ-select-bound} bound each term by $O(D_{\kappa_P}(M))$ or $O(D_{\kappa_G}(M))$, proving $\log K - R = O(D_\kappa(M))$.

\emph{Lower bound on $\log K - R$.} For any null $P$ and any pair $i<j$, setting $O_{ij}(P)=\mathcal{O}(Q^{[i]},Q^{[j]}|_{\F_{u_i}})$ and $F=\{\tau=u_i\}$ gives
\begin{equation}\label{eq:stop-overlap-ub}
\E_P[B_\tau] \le Q^{[i]}(F) + Q^{[j]}(F^c) + (K-2) \le K - O_{ij}(P).
\end{equation}
In the Gaussian case, choosing $(i,j)$ attaining $\kappa_G$ gives a $\nu$-independent overlap $O_{ij}\asymp D_{\kappa_G}(M)$, so $E_k=B_k/(K-O_{ij})$ is valid and yields $\log K - R^G \ge -\log(1-O_{ij}/K)\ge O_{ij}/K = \Omega(D_{\kappa_G}(M))$.

In the Poisson case, \eqref{eq:stop-overlap-ub} loses its improvement as $\lambda\to\infty$, so we tilt one look. Choose $(i,j)$ attaining $\kappa_P$ and an index $h$ with $c_h=c_*$. Put $n=M/c_*$, $D=f_i\mathcal{C}(c_i,c_j)>0$, and $d_n=n^{-1/2}e^{-Dn}=\sqrt{c_*}\,D_{\kappa_P}(M)$. By Lemma~\ref{lem:pair-orders}(ii), $\omega(\lambda):=O_{ij}(P_\lambda)\ge c_0(1+\lambda)^{-1/2}e^{-D\lambda}$, so for $n\ge 1$ and $0<\lambda\le n+1$ (where $1+\lambda\le 3n$),
\[
  \omega(\lambda) \;\ge\; A\,d_n\,e^{D(n-\lambda)_+}, \qquad A = \frac{c_0 e^{-D}}{\sqrt{3}}.
\]
Fix $\epsilon=\min\bigl(1,A/[4(1+(eD)^{-1})]\bigr)$, $t=\epsilon d_n/b_h$, $V=e^{-t(S_h-b_h n)}$, and set $C_k=B_k$ ($k\neq h$) and $C_h=B_h(1+V)/2$. By AM--GM and $b_h n = f_h M$, for every $\theta\le M$,
\[
\E_{Q_\theta}[\log(C_h/B_h)] \ge \tfrac{1}{2}\E_{Q_\theta}[\log V] = \tfrac{t}{2}f_h(M-\theta)\ge 0.
\]
Under $P_\lambda$, since $S_h\sim\Pois(\lambda b_h)$ under $B_h\dd P_\lambda$, exact MGF evaluation gives $\E_{P_\lambda}[B_h V]=e^{L(\lambda)}$ with
\[
  L(\lambda) = b_h\bigl\{(t-1+e^{-t})n + (1-e^{-t})(n-\lambda)\bigr\}.
\]
Averaging \eqref{eq:stop-overlap-ub} for $B$ with the sum bound $K-1+e^{L(\lambda)}$ when replacing $B_h$ by $B_h V$ yields $\E_{P_\lambda}[C_\tau]\le K-\tfrac{1}{2}\{\omega(\lambda)+1-e^{L(\lambda)}\}$. Choose $n$ large enough that $t\le 1$, $nt\le 1/2$, and $\epsilon d_n(n+1)\le 1$. Since $0\le t-1+e^{-t}\le t^2/2$ and $t/2\le 1-e^{-t}\le t$:
\begin{itemize}[leftmargin=1.5em,nosep]
  \item If $\lambda\le n+1$, put $x=(n-\lambda)_+$. Then $L(\lambda)\le \epsilon d_n(1/4+x)\le 1$. By convexity $e^v-1\le 2v$ on $[0,1]$, so $e^{L(\lambda)}-1\le 2\epsilon d_n(1+x)$. Since $(1+x)e^{-Dx}\le 1+(eD)^{-1}$, the definition of $\epsilon$ bounds $e^{L(\lambda)}-1 \le \omega(\lambda)/2$.
  \item If $\lambda>n+1$, then $L(\lambda)\le \epsilon d_n(1/4-1/2)=-\epsilon d_n/4$, so $1-e^{L(\lambda)}\ge \epsilon d_n/8$ via $1-e^{-v}\ge v/2$ on $[0,1]$.
\end{itemize}
In both regimes $\E_{P_\lambda}[C_\tau]\le K - a_0 d_n$ with $a_0=\min(A/4,\epsilon/16)>0$. Dividing $C_k$ by $K-a_0 d_n$ yields a valid process establishing $\log K - R \ge a_0 d_n/K = \Omega(D_{\kappa_P}(M))$.
\end{proof}

\begin{lemma}[Known-alternative stopped lower bound]\label{lem:known-alt-lb}
In the setting of Proposition~\ref{prop:known-alt}, for any $i<j$, let $\xi_j$ be the null matching $Q$ at look $j$, $Q^{[i]}=B_i\dd P_{\xi_j}$ on $\F_{u_i}$, $W=\dd Q^{[i]}/\dd(Q|_{\F_{u_i}})$, and $F=\{W\ge 4\}$. Then every valid process $E$ satisfies
\[
\max_{1\le k\le K} L_k(Q,E) \ge \tfrac{1}{2}\log(3/2)\,Q(F).
\]
\end{lemma}

\begin{proof}
Putting $V_k=E_k/B_k$, stopping at $i$ on $F$ and $j$ on $F^c$ under $P_{\xi_j}$ gives $\E_Q[W\ind_F V_i + \ind_{F^c}V_j]\le 1$. Combining with $\E_Q[V_i]\le 1$ and $\E_Q[V_j]\le 1$ using weights $(\tfrac{1}{4},\tfrac{1}{2},\tfrac{1}{4})$ gives $\tfrac{1}{2}\E_Q[(1+\tfrac{1}{2}W\ind_F)V_i]+\tfrac{1}{2}\E_Q[(1-\tfrac{1}{2}\ind_F)V_j]\le 1$. Jensen's inequality on the equal mixture yields $\max_k L_k(Q,E)\ge \tfrac{1}{2}\E_Q[\ind_F\log((1+W/2)/2)]\ge \tfrac{1}{2}\log(3/2)\,Q(F)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:known-alt}]
\emph{Lower bound.} In Lemma~\ref{lem:known-alt-lb}, $W$ depends only on $S_i$, whose laws under $Q$ and $Q^{[i]}$ are $\Pois(Mb_i/c_i)$ vs.\ $\Pois(Mb_i/c_j)$ (Poisson) or normals of variance $b_i$ and separation $\sqrt{Mb_i}\,|w_j-w_i|$ (Gaussian). Choosing $(i,j)$ attaining $\gamma_P$ or $\gamma_G$ and applying Lemma~\ref{lem:pair-orders} yields $\Reg(M)=\Omega(D_\gamma(M))$.

\emph{Upper bound.} Let $\xi_k$ be the null matching $Q$ at look $k$, and let $Z$ be an auxiliary process (Poisson of rate $\xi$ or Brownian motion with drift $\xi$, under law $H_\xi$) observed at $b_1,\dots,b_K$, so that $S_k$ under $B_k\dd P_\xi$ has law $Z_{b_k}$ under $H_\xi$ and $S_k$ under $Q$ has law $Z_{b_k}$ under $H_{\xi_k}$. Apply Lemma~\ref{lem:succ-select} to $A_k=H_{\xi_k}$ on the auxiliary grid to obtain $(\alpha_k)$, and define the $\xi$-free conditional expectations $v_k(Z_{b_k})=\E_{H_\xi}[\alpha_k\mid Z_{b_k}]\in(0,1]$ (common across $\xi$ because $\dd H_{\xi'}/\dd H_\xi$ depends only on $Z_{b_k}$). Setting $E_k=B_k v_k(S_k)$ satisfies $\E_{P_\xi}[E_\tau]\le \sum_k \E_{P_\xi}[E_k]=\sum_k\E_{H_\xi}[\alpha_k]=1$, and conditional Jensen gives $L_k(Q,E)=\E_{H_{\xi_k}}[-\log v_k(Z_{b_k})]\le \E_{H_{\xi_k}}[-\log\alpha_k]$. Applying \eqref{eq:succ-select-bound} and Lemma~\ref{lem:pair-orders} yields $\Reg(M)=O(D_\gamma(M))$.
\end{proof}

\section{Exact Scope of the Auxiliary Lean~4 Verification}\label{app:lean}

Selected algebraic, variational, and abstract structural ingredients of this paper are formalized in Lean~4 (\texttt{v4.36.0} with Mathlib) across two modules in \texttt{lean/}: \texttt{FiniteBaseline/\allowbreak AlignmentAndStructural.lean} (16 public theorems) and \texttt{FiniteBaseline/\allowbreak VariationalOptimizer.lean} (20 public theorems; two additional modules in the same workspace formalize results of our companion paper \citealp{companion2026condgro}, for 82 audited theorems overall). Running \texttt{bash lean/verify.sh} checks zero forbidden constructs (\texttt{sorry}, \texttt{admit}, \texttt{axiom}, \texttt{native\_decide}, \texttt{unsafe}, etc.), clean compilation with zero proof/linter warnings, and axioms strictly within \texttt{[propext, Classical.choice, Quot.sound]}.

To ensure complete transparency and avoid any overstatement of formal coverage, Table~\ref{tab:lean-map} states the \emph{exact} scope of what each Lean~4 declaration proves, followed by an explicit inventory of all claims proved on paper and \emph{not} formalized in Lean~4.

\begin{table}[t]
\centering
\scriptsize
\caption{Exact, strictly bounded mapping between Paper~B ingredients and Lean~4 declarations (36 public theorems in Paper~B's two modules, audited in \texttt{lean/Verify.lean}).}
\label{tab:lean-map}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.22\textwidth} >{\raggedright\arraybackslash}p{0.31\textwidth} >{\raggedright\arraybackslash}X@{}}
\toprule
Paper~B Ingredient & Lean~4 Identifiers & Exact Formalized Scope (with Hypotheses) \\
\midrule
Eqs.~\eqref{eq:poisson-numeraire}, \eqref{eq:gaussian-numeraire} & \texttt{poisson\_pathwise\_\allowbreak lr\_cancel}, \texttt{gaussian\_pathwise\_\allowbreak lr\_cancel} & Pointwise algebraic cancellation of the null parameter $\lambda$ or $\nu$ in finite-prefix likelihood ratios. \\
Thm.~\ref{thm:alignment-fixedK}(i)--(ii) & \texttt{alignment\_weighted\_\allowbreak lower\_bound}, \texttt{alignment\_uniform\_\allowbreak lower\_bound}, \texttt{posterior\_entropy\_\allowbreak le\_affinity\_sum}, \texttt{poisson\_affinity}, \texttt{gaussian\_affinity} & \textbf{Jensen step and affinity bounds only:} assumes the stopped-validity inequality \texttt{hstop} as a hypothesis; randomized stopping construction and mutual-information identification are proved on paper. \\
Rem.~\ref{rem:supermartingale} & \texttt{common\_supermartingale\_\allowbreak mean\_bound}, \texttt{expected\_extended\_\allowbreak log\_nonpos}, \texttt{common\_supermartingale\_\allowbreak zero\_power}, \texttt{post\_baseline\_\allowbreak stop\_collapse} & \textbf{Abstract change-of-measure step only:} assumes \texttt{hchange} ($Q=H\cdot P$, $H\in\F_0$) and \texttt{hbase}; instantiation on Poisson/Gaussian filtrations is proved on paper. \\
Prop.~\ref{prop:two-look-tv}, Lem.~\ref{lem:known-alt-lb} & \texttt{two\_look\_tv\_identity}, \texttt{gaussian\_two\_look\_tv}, \texttt{known\_alt\_stopped\_\allowbreak lower\_bound} & Two-look TV identity (abstract and Gaussian); stopped-constraint Jensen step for Lemma~\ref{lem:known-alt-lb} (assuming \texttt{hstop}; asymptotic $M^{-1/2}e^{-\gamma M}$ rate not formalized). \\
Prop.~\ref{prop:var-opt}, Eq.~\eqref{eq:I-closed-form} & \texttt{I\_closed\_form\_lt\_one}, \texttt{I\_closed\_form\_gt\_one}, \texttt{variational\_optimizer\_\allowbreak r\_lt\_one}, \texttt{variational\_optimizer\_\allowbreak r\_gt\_one\_boundary}, \texttt{variational\_optimizer\_\allowbreak r\_gt\_one\_interior} & Closed-form integrals and unique optimizer $x_*$ for the piecewise-coded variational objective \texttt{J} (identification of \texttt{cut r x} with $\int_{D(x)}$ is verified by hand). \\
Eqs.~\eqref{eq:Hd-def}, \eqref{eq:CdG-def} & \texttt{Hd\_eq\_gaussian\_tv}, \texttt{Hd\_antitone\_in\_d}, \texttt{Hd\_le\_H0}, \texttt{Hd\_sublinear\_scaling}, \texttt{Hd\_tendsto\_H0}, \texttt{gaussian\_arc\_length} & Analytical properties and limit of $H_d$ plus the Gaussian arc-length integral $\int_0^U (1+u)^{-3/2}\dd u$. \\
Thms.~\ref{thm:gaussian-master}, \ref{thm:nef-rate} (integrals only) & \texttt{gaussian\_l2\_\allowbreak martingale\_integral}, \texttt{nef\_change\_of\_\allowbreak measure\_integral} & \textbf{Auxiliary 1D calculus identities only:} $\int_0^\infty M(1+u)^{-2}e^{Mu/(1+u)}\dd u=e^M-1$ and $\int_0^\infty(1+x/2)e^{-x/2}\dd x=4$. \\
Auxiliary lemmas (9 remaining) & \texttt{log\_one\_add\_le\_sqrt}, \texttt{hasDerivAt\_c}, \texttt{hasDerivAt\_log\_c}, \texttt{c\_strictMonoOn}, \texttt{c\_strictAntiOn}, \texttt{I\_lt\_two\_sqrt\_\allowbreak of\_r\_lt\_one}, \texttt{I\_strict\_lt\_two\_\allowbreak sqrt\_of\_r\_lt\_one}, \texttt{alignment\_exists\_\allowbreak ge\_weighted\_average}, \texttt{bernoulli\_pooled\_evar} & Elementary calculus, monotonicity, and finite-sum helper lemmas used inside the two Paper~B modules (plus the one-line Bernoulli pooled-mean e-variable check). \\
\bottomrule
\end{tabularx}
\end{table}

\subsection*{Claims Not Formalized in Lean~4}

For clarity, the following main theorems and probabilistic arguments are proved analytically in Sections~\ref{sec:structural}--\ref{sec:gaussian-nef} and Appendices~\ref{app:snell-rational}--\ref{app:fixedK-proofs} and are \emph{not} formalized in Lean~4:
\begin{enumerate}[label=(\arabic*),leftmargin=1.8em,nosep]
  \item All asymptotic minimax theorems: Theorems~\ref{thm:alignment-fixedK}(iii), \ref{thm:poisson-grid}, \ref{thm:poisson-cont}, Corollary~\ref{cor:poisson-outer}, Theorem~\ref{thm:gaussian-master}, Corollary~\ref{cor:gaussian-iid}, Theorem~\ref{thm:nef-rate}, and Proposition~\ref{prop:known-alt}'s $M^{-1/2}e^{-\gamma M}$ orders;
  \item All stochastic-process and filtration constructions: Lemma~\ref{lem:rao-blackwell} (Rao--Blackwell Snell reduction), the continuous-time Poisson semimartingale and Gaussian It\^o martingale expansions, the causal simultaneous-bridge-exclusion lower bounds, and the discrete residual conditioning of Corollary~\ref{cor:gaussian-iid};
  \item Proposition~\ref{prop:jeffreys} (Fisher/Jeffreys equivalence), Proposition~\ref{prop:curved-counterexample} (disconnected near-tie counterexample), and Proposition~\ref{prop:fixed-null-snell} (fixed-null Snell limit; Remark~\ref{rem:snell-counterexample} is instead checked in pure rational arithmetic via Python \texttt{fractions.Fraction}).
\end{enumerate}

\end{document}